\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{researchdesk}
\newcommand{\RDTableHead}{\rowcolor{RDTable}}
\usepackage[unicode]{hyperref}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\title{Beyond Pairing in the Parallel Repetition\\of the Magic Square Game}
\author{Kenny Choi}
\date{2 January 2027}
\RDKind{Preprint}
\RDVersion{v1.0}
\RDShortTitle{Beyond pairing in the magic square game}
\RDBylineNote{Independent researcher}
\hypersetup{pdftitle={Beyond Pairing in the Parallel Repetition of the Magic Square Game},pdfauthor={Kenny Choi},pdfsubject={Preprint v1.0. Classical parallel repetition.},pdfkeywords={Mermin--Peres magic square, parallel repetition, nonlocal games, Bell inequalities, correlated sampling}}
\newtheorem{thm}{Theorem}

\newcommand{\E}{\mathrm{E}}

\newcommand{\one}{\mathrm{1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\la}{\lambda}

\newcommand{\calJ}{\mathcal J}
\newcommand{\calN}{\mathcal N}

\begin{document}
\maketitle
\begin{abstract}
In two independent magic square games, the best separate strategies win both games on 64 of 81 input pairs. Joint classical play raises the count to 66. Can larger blocks improve on pairing? We prove that for every $n\ge179$, classical players can win all $n$ games on more than $66^{n/2}$ input pairs. If at least one player in each position answers using only that position's question, the count is at most $66^{n/2}$ at every length. We identify the exponential rate of the unrestricted all-win probability with a regularized matrix norm and bound it between $(1+\sqrt3)/3$ and $0.911933$. The upper bound is computer assisted. The exact rate and the first unrestricted crossing remain open.
\end{abstract}

\section{Can joint play improve on pairing?}
Let $[3]=\{0,1,2\}$. Alice receives row indices $x\in[3]^n$ and Bob column indices $y\in[3]^n$, independently and uniformly. In position $i$ Alice returns an even-parity row of three bits on input $x$, and Bob returns an odd-parity column on input $y$. They win if their bits at the intersection agree in every position. Each player may use their entire input. No communication or entanglement is allowed. Fixing all random coins independent of the questions reduces the maximization to deterministic rules.

For each strategy let $M_{xy}\in\{0,1\}$ indicate a win on all games. Let $W(n)$ and $S_n$ be the maxima of its entry sum and Euclidean operator norm, respectively, with $W(0)=S_0=1$. Products on disjoint blocks make both sequences supermultiplicative. Their root limits equal their root suprema, by repeating a fixed block and filling the remainder with single games. Put
\[
 \rho=\lim_{n\to\infty}\big(W(n)/9^n\big)^{1/n},
 \qquad \la=1+\sqrt3,\qquad D=2.735799.
\]
\begin{thm}\label{main}
For all $n\ge179$, $W(n)>66^{n/2}$. For every $n$, any rule in which at least one player per position uses only the question there wins at most $66^{n/2}$ pairs, with equality attainable for even $n$. Without that restriction,
\[
 W(n)\le 3^n S_n\le (3D)^n,\qquad
 \frac{\la}{3}\le \rho=\frac13\sup_{k\ge1}S_k^{1/k}\le 0.911933.
\]
\end{thm}
Araújo, Hirsch and Quintino \cite[Sec.~4.1, pp.~8--9]{ahq} reported the exact two-copy value and lower bounds of 528 and 4,356 wins at three and four copies. They proposed the all-win extrapolation $(\sqrt{66}/9)^n$ as an upper bound conditional on the absence of further strategies. Our result rules out that extrapolation. The distinction between exact and heuristic counts also appears in the local column of \cite[Table III]{mbdv}. We make no determination of $W(5)$ or $W(6)$.

The gain from 64 to 66 comes from making losses coincide. Section~\ref{restricted} shows how far this can go when one side in each position stays local. Section~\ref{construction} gives the players a common list of targets. They stop separately. We count wins in which both stop at the same target.

For the upper bound we weight the wins by a pair of singular vectors. Deleting a position constrains the resulting distribution. Predicting a digit from several observations constrains its entropy. Section~\ref{return} gives a sufficient condition for equality at the lower endpoint. Appendix~\ref{process} traces the decisions behind the proofs.

\clearpage\section{What one-sided play can achieve}\label{restricted}
At position $i$, freeze the other questions $u=x_{-i},v=y_{-i}$. Write $A_u$ for the three rows Alice would give and $B_v$ for the three columns Bob would give. The error mask $A_u\oplus B_v$ has odd weight, so the marginal win probability is at most $8/9$. A rule is \emph{one-sided at $i$} if either $A_u$ is constant in $u$ or $B_v$ is constant in $v$. The side can vary by position.

We prove the ceiling under a weaker hypothesis. Suppose the positions split into $I,J$ and each has a guaranteed loss, regardless of any remaining inputs, of the indicated form
\begin{equation}\label{guarantee}
 i\in I:\quad x_i=s_i,\ y_i=f_i(x_{-i}),
 \qquad j\in J:\quad y_j=t_j,\ x_j=h_j(y_{-j}).
\end{equation}
Here $s_i,t_j$ are fixed digits. A constant Bob table has an odd row, so each Alice table must disagree somewhere along that row. This gives the first form. A constant Alice table has an even column and gives the second.

We can keep just these errors. In $I$ let Bob return the unit vector at $s_i$. Alice returns zeros unless $x_i=s_i$, then ones except at $f_i(u)$. In $J$ exchange players and complement bits, which restores both parities. These replacements are simultaneous, legal and preserve every previous win. They also realize any single hole in one game, giving $W(1)=8$.

If the marginal is $8/9$, every mask is a single hole. Its column is determined by $u$ from the column parities, its row by $v$ from the row parities. If both vary, a rectangle of two contexts per side gives four distinct holes. Their XOR would be nonzero, whereas each table occurs twice. A fixed row forces the mask to depend only on $u$, hence $B_v$ is constant. A fixed column similarly forces $A_u$ constant. Thus optimizing under \eqref{guarantee}, under one-sidedness everywhere, or under optimality of every marginal gives the same maximum.

\subsection{A two-draw bound}
After replacement, condition on $Z=(x_J,y_I)$. Avoiding all $I$ losses now depends only on $x_I$, and avoiding all $J$ losses only on $y_J$. Let $U(Z),V(Z)$ be the respective probabilities. Success has probability $\E UV$. To bound $\E U^2$, draw $x_I,x'_I$ independently at common $x_J$. For each $i$ where either digit equals $s_i$, at least one value of $y_i$ is forbidden. Given the two words, the $y_i$ are independent. Averaging the product of these bounds gives
\[
 \E U^2\le \left(\frac49+\frac59\cdot\frac23\right)^{|I|}
          =(22/27)^{|I|},\qquad
 \E V^2\le(22/27)^{|J|}.
\]
Cauchy--Schwarz gives $9^n\E UV\le66^{n/2}$. No independence of the original error events is needed.

For two copies, with $x=(r,z)$ and $y=(s,t)$, use the first form with $r=0,s=z$ and the second with $t=0,z=s$. In this realization Bob's first triple is fixed and Alice's second is fixed. With unit vectors $e_a$, the replies are
\[
\begin{array}{c|cc}
 &\text{Alice}&\text{Bob}\\ \hline
 1 & (1,1,1)-e_z\text{ if }r=0,\ \mathrm{0}\text{ otherwise} & e_0\\
 2 & (0,1,1)& e_s\text{ if }t=0,\ (1,1,1)\text{ otherwise}
\end{array}
\]
Loss occurs on $z=s$ and $(r=0\ \text{or}\ t=0)$, of size $3\cdot5=15$. This gives 66 wins.

To prove optimality without restrictions, count the errors. There are at least nine first-copy errors by freezing the second pair. For a fixed first pair, the first error as a function of the second questions has the form $a(z)\oplus b(t)$. It occurs either zero times or at least three times. Indeed a varying $a$ causes a loss in each column, and a constant $a$ gives whole columns. If $j$ first pairs have errors, there are at least $\max(9,3j)$ first errors and at least $9-j$ additional second errors by parity. The sum is at least 15.

\clearpage\section{A construction beyond pairing}\label{construction}
\subsection{Choosing a target without communication}
Fix a nonempty $K\subseteq\{0,\dots,n\}$. Choose a common uniform random ordering of the $9^n$ pairs of target strings $(a,b)$ before play. Alice takes the first pair with $\#\{i:x_i=a_i\}\in K$. Bob takes the first with $\#\{i:y_i=b_i\}\in K$. Each plays the one-hole rule with the target pair they selected. For a common target the holes are $(a_i,b_i)$. They need no information about the other stopping time.

For example, let $n=2$ and $K=\{1\}$. Suppose the first target matches Alice's first digit and Bob's second digit only. Both accept, but in each position one coordinate of the target misses, so neither hole is hit. If instead both match only in the first position, they both accept and lose. Thus we count common acceptances with disjoint match sets.

For fixed inputs each acceptance set has size $3^n A$, and their intersection has size $A^2$, where
\[
 A=\sum_{i\in K}\binom ni2^{n-i},\qquad
 G=\sum_{\substack{i,j\in K\\i+j\le n}}\binom ni\binom{n-i}j2^{2n-i-j}.
\]
Exactly $G$ common targets have disjoint match sets, by choosing the two sets in order and allowing two choices for each nonmatch. For fixed inputs the first target in the union is uniform there by exchangeability of the ordering. If it belongs to these $G$, both players select it and win. Averaging over inputs and fixing one whole ordering at least as good as the mean gives
\begin{equation}\label{first}
 W(n)\ \ge\ \left\lceil\frac{9^nG}{A(2\cdot3^n-A)}\right\rceil.
\end{equation}
The same ordering is fixed for all inputs. Wins from different choices can only improve the bound.

For $n\ge41$ and $K=\{0,\ldots,41\}$ replace the denominator in \eqref{first} by the larger $2\cdot3^n A$. To compare the resulting real lower bound with $66^{n/2}$, square their ratio and use integer division.
\begin{RDTable}
\begin{tabular}{rcr}
\RDTableHead
Length $n$ & Largest accepted count & $\lfloor 10^6 (3^n G)^2/(4A^2\,66^n)\rfloor$\\
178 & 41 & $987\,028$\\
179 & 41 & $1\,005\,909$\\
180 & 41 & $1\,021\,661$
\end{tabular}
\end{RDTable}
The last two entries exceed a million. The entry at 178 only tests this particular lower bound. The strict inequalities propagate by $W(n+2)\ge66W(n)$, separately in each parity. This proves existence without locating the first crossing. Appendix~\ref{order} shows why 179 is the threshold for the \emph{mean} of one specific ordering protocol.

\subsection{The limiting separation}
For $K=\{k\}$, $2k\le n$, the probability bound before rounding is
$\binom{n-k}k 2^{n-k}/(2\cdot3^n-A)$. The numerators sum over $k$ to $L_n$, counting tilings by monomers and dominoes in two colors per tile. Thus $L_0=1,L_1=2$, and $L_n=2L_{n-1}+2L_{n-2}$. One numerator is at least $L_n/(\lfloor n/2\rfloor+1)$, so $\rho\ge\la/3>\sqrt{66}/9$. Indeed $L_n=(\la^{n+1}-(1-\sqrt3)^{n+1})/(2\sqrt3)$ and the denominator is at most $2\cdot3^n$. The strict comparison reduces to $3\sqrt3>5$. This argument alone gives a strict asymptotic separation.

\clearpage\section{Structure at the lower rate}
Let $t$ be the number of coordinates of a deterministic rule with neither guarantee in \eqref{guarantee}. Fixing both words on those coordinates preserves all other guarantees. Drop their tests and sum the restricted bound over the $9^t$ choices. Thus the count $w_n$ obeys
\[
 w_n\le9^t66^{(n-t)/2},\qquad
 \liminf_{n\to\infty}\frac{t}{n}\ge
 \frac{\log(3\la/\sqrt{66})}{\log(9/\sqrt{66})}>0.086
 \quad\text{if }\liminf_{n\to\infty}(w_n/9^n)^{1/n}\ge\la/3.
\]
The limit statement follows by taking logarithms, also along any unbounded sequence of lengths. In each of these $t$ positions both players use exterior questions, and some slice has at least three errors. The argument allows such slices to be rare. To check the decimal comparison, substitute $\sqrt3>1.73205$ and use $(3\cdot273205)^{1000}>10^{5000}\cdot66^{457}\cdot 9^{86}$.

\subsection{A spectral characterization}\label{spectral}
Testing constant vectors gives $W(k)\le 3^k S_k$. To prove the converse at the level of rates, fix any $k$-copy matrix $M$ with norm $\sigma>0$, set $N=3^k$, and take nonnegative unit singular vectors $u,v$. They exist by maximizing the bilinear form and taking absolute values. Give $(a,b)$ probability $u_a M_{ab} v_b/\sigma$.

Use $m$ blocks of $M$ and $m$ of $M^\top$, implementing the latter by exchanging the rules and complementing every output bit. In a shared trial uniformly and independently permute the three symbols of each input digit on each side. Each player applies the block rules on their transformed words and reindexes their output bits by the opposite permutations. For instance, if Bob permutes a digit by $\tau$, Alice puts her transformed bit $\tau(j)$ at column $j$. The permutations are shared, so this is local. For any fixed input the transformed blocks $a_1,\dots,a_{2m}$ and $b_1,\dots,b_{2m}$ are independent uniform. Set
\[
 A_*=\prod_{j=1}^m u_{a_j}v_{a_{m+j}},\qquad
 B_*=\prod_{j=1}^m v_{b_j}u_{b_{m+j}}.
\]
Each accepts if the same shared uniform number in $[0,1]$ lies below their own squared amplitude. Each has acceptance probability $N^{-2m}$. When the histograms of $(a_j,b_j)$ and $(b_{m+j},a_{m+j})$ coincide, the amplitudes agree. Joint acceptance then has weight $A_* B_*$. Summed over winning pairs with this coincidence, the trial probability is $N^{-4m}\sigma^{2m}$ times the probability that two independent samples of size $m$ from the law on winning pairs have identical histograms. Each of the $2m$ block weights contributes a factor $\sigma$ when normalized. There are at most $(m+1)^{N^2}$ histograms. Thus the sum of squared histogram probabilities is at least $(m+1)^{-N^2}$ by Cauchy--Schwarz.

Repeat independent trials, each side using its first acceptance. Dividing the favorable probability by the probability of either accepting, which is at most $2N^{-2m}$, gives
\[
 W(2km)/9^{2km}\ge (\sigma/N)^{2m}/\big(2(m+1)^{N^2}\big).
\]
Indeed a finite trial cap with legal defaults approaches this guarantee by the geometric sum, and the coins can be fixed for each cap. Taking roots with $k$ fixed proves $3\rho=\sup_k S_k^{1/k}$. At one copy parity and entrywise domination reduce the norm to the single-hole matrix. For the hole at $(0,0)$ the matrix annihilates $(0,1,-1)$ and sends $(a,b,b)$ to $(2b,a+2b,a+2b)$. Its eigenvalues are $1\pm\sqrt3,0$. Hence $S_1=\la$. Equality at the lower rate is equivalent to $S_k\le\la^k$ for every $k$.

\clearpage\section{From a long game to one position}\label{long}
We prove $S_n\le D^n$ by induction. At a first failure choose $M$ of length $n\ge1$ and norm $\sigma>D^n$. Then $S_{n-1}/\sigma<1/D$. Choose one nonnegative unit singular pair $f,g$ and use the law
\[
 \Pr(X=x,Y=y)=f(x)M_{xy}g(y)/\sigma .
\]
Its marginals are $f^2,g^2$. Reverse the same pairs by complemented transposition, interchanging $f$ and $g$. In each orientation call the hidden word $X$ and the observed word $Y$. Write $\E_*$ for the average of the two expectations.

Insertion and prediction will use the same conditional law.

At position $i$ a \emph{view} is a player's table at the given exterior word together with the actual digit. Encode an observed table by its complemented transpose, so both alphabets consist of even-row tables with a marked row. Call the views $p,q$ respectively. They are compatible, meaning the original played bits agree. Their joint distribution under $\E_*$ is symmetric. Write $w$ for the law of $q$ conditional on the \emph{whole} hidden word. Different words with the same $p$ may give different $w$.

\subsection{Selections}
A selection $s$ chooses one digit per table on each side. Write $I_s(p)$ for the hidden selection indicator. Let $b_s(q)\ge0$ vanish off the observed selection. Use the fixed normalization $D_0=2.7358056>D$. Put
\begin{equation}\label{select}
 T_s(p,w)= I_s(p)\Big(\sum_q w_q b_s(q)\Big)^2-D_0^{-2}\sum_q w_q b_s(q)^2.
\end{equation}
Insert the chosen digit in each exterior word. Each player can form the table of all three replies from the exterior alone. Keep the selected submatrix $N_s$ of $M$. Dropping the focal test gives a legal $(n-1)$-copy strategy dominating $N_s$, so $\norm{N_s}\le S_{n-1}$. Multiply the selected entries of $g$ by $b_s$, giving $g_s$. At a selected hidden word $x$ the corresponding output of $N_s g_s$ is $\sigma f(x)\sum_q w_q b_s(q)$. If $f(x)=0$, it vanishes by $Mg=\sigma f$ and nonnegativity. Squaring and summing bounds the expectation of the first term by $(S_{n-1}/\sigma)^2\norm{g_s}^2$, with $\norm{g_s}^2=\E b_s(q)^2$. Thus, with $T=\sum_s T_s$ and $B_*(q)=\sum_s b_s(q)^2$, in both directions
\begin{equation}\label{slack}
 \E_*T\le (D^{-2}-D_0^{-2})\,\E_* B_*(q).
\end{equation}

\subsection{Prediction from four observations}
Given $X$, draw four conditionally independent observed words $Y^1,\ldots,Y^4$. In each position predict the digits of $Y^2,Y^3,Y^4$ from the views there of the strictly earlier observations. Predict the hidden digit from all four observed views. No prediction uses the hidden table. Let $G_p(w)$ be the expected mean of the four negative natural log probabilities given the hidden word. The views in these draws are iid from $w$. Then
\begin{equation}\label{entropy}
                  \log\sigma\le\sum_{i=1}^n \E_* G_{p_i}(w_i).
\end{equation}

In nats, expand the joint entropy in the order $Y^1,\ldots,Y^4,X$ and subtract $H(Y^1)$. The result is $H(X)-H(Y)+4H(Y\mid X)$. Each remaining conditional word entropy is at most the sum of its digit prediction losses in expectation. The product predictions give a law conditional on the preceding words. Relative entropy is nonnegative by $\log t\le t-1$. From the winning law,
\[
 H(X,Y)=\log\sigma+\tfrac12(H(X)+H(Y)),\qquad
 H(X\mid Y)+H(Y\mid X)=2\log\sigma.
\] Averaging cancels the marginal difference, leaving $4\log\sigma$. Divide by four for \eqref{entropy}.

\clearpage\subsection{How the two tests interact}
The mean prediction cost is quartic in $w$. Selections control a quadratic. We first bound the quartic on the 32 contacts of each active view by one quadratic, then pay for all remaining observations using the same selection budget. Individual prediction costs may be high in one direction. Symmetry after averaging lets us transfer part of that cost to the other direction. The reference distribution specifies only a predictor and an expansion point. To see why the distinction matters, suppose two hidden words give the same view and different chances $p_1,p_2$ of observing some event. For equally likely words the probability of seeing the event twice is $(p_1^2+p_2^2)/2$. Replacing the word by its view gives $((p_1+p_2)/2)^2$, losing $(p_1-p_2)^2/4$. Both the selection square and the four draws must use the first conditioning.

\section{The reference distribution and selections}\label{model}
Pack a binary table as the integer whose bit $3i+j$ is its entry at $(i,j)$, starting with bit zero. Order the 64 even-row tables by this integer and index views by three times the zero-based table index plus the digit. A table is called active if exactly one column is even. The other tables have three even columns. There are 144 active views among 192. Each hidden view allows 96 compatible observations.

For a compatible pair, XOR the hidden table and the observed table restored to ordinary column orientation. Move the played cell to $(0,0)$ by row and column permutations, minimizing the packed mask. Call the minimum $d(p,q)$ and set $e(p,q)=\min(d(p,q),d(q,p))$. A pair is a \emph{contact} when $e$ is listed below. For active $p$ give each such $q$ the tabulated numerator divided by $S=21887779559844784$, and assign zero elsewhere. Denote this row by $\pi_p$. At inactive $p$ use the zero row.
\begin{RDTable}
\begin{tabular}{rrr@{\qquad}rrr}
\RDTableHead
$e$ & Number & Numerator & $e$ & Number & Numerator\\
2 & 4 & 2287171098192428 & 176 & 4 & 11068018048858\\
16 & 4 & 3129700063850826 & 182 & 8 & 12630885189082\\
50 & 8 & 6346268437273 & 434 & 4 & 6051402616374
\end{tabular}
\end{RDTable}
The counts are per active row. Direct enumeration in Section~\ref{arithmetic} checks symmetry, the absence of inactive contacts, row sums one on active views and observed-digit masses at least $0.21$ there.

\subsection{Predictions and their costs}
The model draws a hidden view uniformly among active views and then iid observations from its row. After a prefix $q_1,\ldots,q_j$ give each candidate hidden view $h$ weight $\prod_{a=1}^j\pi_h(q_a)$. Normalize and average the digit marginal of $\pi_h$ for the next observed prediction, or the point mass on the digit of $h$ for the final hidden prediction. Mix each prediction with $1/1000$ uniform probability on the triple. Use the uniform triple if all weights vanish.

The hidden loss is at most $\log3000<8.01$, and each observed loss at most $\log(100/21)<1.57$. Thus the mean is at most $3.18$. If any observation is inactive, the hidden prediction falls back to uniform, with loss $\log3<1.10$. The mean is then below $1.453$. If the first observation is active, the next prediction before mixing gives each digit probability above $0.30$, by summing the two-step model probabilities (Section~\ref{arithmetic}). An inactive first observation gives a uniform prediction. In either case the first observed loss is below $\log(10/3)<1.205$, so the general bound on the mean improves to $3.08875$.

\clearpage\subsection{A family of quadratic inequalities}
Use the eight seeds of Appendix~\ref{data}. In each seed the two digit strings choose the hidden and observed digits in table order. The observed amplitude $b_s$ on a selected digit is the corresponding numerator divided by $10^{14}$. For the following expansion define a hidden amplitude $a_s$, zero off selection. On a selected inactive view use the listed numerator divided by $10^{14}$. On a selected active view set $a_s(p)=\sum_q\pi_p(q)b_s(q)$.

Transform each seed by all $36$ independent row and column permutations and all $16$ simultaneous XOR flips with even rows and columns. Apply permutations first, then the same flip to both tables in ordinary orientation. Carry digits with the corresponding row or column, and amplitudes with the selections. In encoded observed orientation the permutations exchange roles and the flip transposes. Use the $8\cdot576=4608$ terms with multiplicities in either direction.

Let $B_p$ have entries $b_s(q)$, rows indexed by $s$ with $I_s(p)=1$ and columns by compatible $q$. Let $a_p$ collect the corresponding $a_s(p)$. Define
\begin{align*}
 L(p,q)&=\sum_s\big(2a_s(p)b_s(q)-a_s(p)^2-D_0^{-2}b_s(q)^2\big),\\
 P(p,q)&=\tfrac12\big(L(p,q)+L(q,p)\big).
\end{align*}
Expanding the square gives
\begin{equation}\label{square}
 \sum_s T_s(p,w)=\norm{B_p w-a_p}^2+\sum_q L(p,q)w_q.
\end{equation}
Indeed for a selected hidden view the first summand in \eqref{select} expands as
\[
 (b_s\cdot w)^2=(b_s\cdot w-a_s(p))^2+
              \sum_q\big(2a_s(p)b_s(q)-a_s(p)^2\big)w_q .
\]
For an unselected hidden view only the observed cost remains. The last cost in $L$ includes terms with $I_s(p)=0$. At active $p$, $a_p=B_p\pi_p$.

\subsection{Symmetry of the test}
These transformations act transitively on active views. Align the marked row and the unique even column independently. The remaining table difference is even on every line and so is an allowed flip. A directed class likewise determines the orbit of a compatible pair. After aligning marked cells and masks, the two table differences agree, one row-even and the other column-even. Thus a common flip suffices. The kernel, predictions and expanded selection list respect these relabelings. Exchanging the two views transposes the disagreement mask.

We assume no symmetry of the strategy, its singular vectors or $w$. The 32 contacts can even have zero mass. Write $W_p(d)=\norm{B_p d}^2$. At active $p$, subtracting the tangent at $\pi_p$ from the selection square leaves exactly $W_p(w-\pi_p)$ in \eqref{square}. We retain this term to control the curvature of the prediction loss, even when probability moves away from the contacts.

\section{A common quadratic bound}\label{finite}
Fix an active $p$. Write $\calJ$ for its 32 contacts, $\calN$ for its 64 other compatible observations and $\pi=\pi_p$. On each quartet of contacts take the mean of the four losses, using $p$'s digit as the hidden outcome. Replace each loss by its rational upper estimate from Section~\ref{arithmetic}. Average over the 24 orders and extend by multilinearity to a symmetric form $g$ (local notation). For any law $v$ on $\calJ$, $g(v^4)$ bounds the expected mean loss for four independent draws from $v$. Put
\[
 g_0=g(\pi^4),\qquad \ell_i=4\big(g(e_i,\pi,\pi,\pi)-g_0\big),
 \qquad \ell\pi=0 ,
\]
where $e_i$ is a unit vector. We use one rounded polynomial throughout, including in signed differences. The constant $g_0$ is common to all active views. For any directed coefficient $a_p(q)$ write $\operatorname{sym}a=(a_p(q)+a_q(p))/2$.

\clearpage\subsection{The finite certificate}
The following inequalities are checked in Section~\ref{arithmetic}. The auxiliary row $h$ on $\calJ$ satisfies $h\pi=0$. Like $\ell$ it is constant on directed classes. On contacts,
\begin{equation}\label{scalar}
 .994<g_0<.994128,\quad
 \operatorname{sym}\ell-P\le .012262,\quad
 \operatorname{sym}(\ell-h)\le .003345.
\end{equation}
For all views $B_*<727.546$. On compatible noncontacts, $P$ is at least $20.491329$, $4.011171$, $9.232523$ for zero, one, two active views respectively.

For each unordered pair $k,l$ of contacts, allowing repeats, take a symmetric matrix $F_{kl}$ on $\calJ$. A single symmetric $H$ dominates all 528 of them on vectors of sum zero. For every quartet $I$ of contacts with repetitions, the certificate gives
\begin{equation}\label{expansion}
 g_I\le g_0+10^{-7}+\frac14\sum_{i\in I}\ell_i
 +\frac16\sum_{\{i,j\}\subset I}(e_i-\pi)^\top F_{kl}(e_j-\pi).
\end{equation}
Here positions are distinguished and $k,l$ occupy the complementary positions. Under four independent draws from $v$, conditioning on those two positions leaves the other two independent. Applying $F_{kl}\preceq H$ to $v-\pi$ therefore gives
\begin{equation}\label{common}
 g(v^4)\le g_0+10^{-7}+\ell(v-\pi)+(v-\pi)^\top H(v-\pi).
\end{equation}
This is a quadratic comparison only after averaging those two slots. It would not justify replacing a matrix inside a signed cross term pointwise. The same $H$ works for every $v$.

\subsection{Allowing observations outside the contacts}
Set $\alpha=.95$ and for $i\in\calN$ put
\[
 (c_i,U_i)=
 \begin{cases}
 (2.095,\ \alpha P(p,i)) & i\text{ active},\\
 (.459,\ 2\alpha P(p,i)-2.186)& i\text{ inactive}.
 \end{cases}
\]
In either case $U_i>4c_i$. The $c_i$ will pay for seeing the first noncontact. The $U_i$ are the amounts we can afford after averaging the two directions.

For control variables $(x,t)$ define
\[
 \tau(x)=\max_{a\in\{1,2,4,8,16,32,64\}}\{2a-a^2(1-x)\},\qquad
 d_i=(U_i-4c_i)\tau(x)+(3+2x+t)c_i .
\]
Use the eight knots $0,1/3,2/3,5/6,11/12,23/24,47/48,1$. Test the eight controls $(b,b^2)$ at these knots and the seven controls $((b+b')/2,bb')$ for consecutive knots $b,b'$. At each control the certificate gives a symmetric matrix $R$ on $\calN$ with $2R_{ij}\le d_i+d_j$ and
\begin{equation}\label{matrix}
 t\,z^\top H z+50(hz)^2\le
 \alpha W_p(u,z-y\pi)+(1+x+t)y\,\ell z+u^\top R u .
\end{equation}
This holds for all real $u$ on $\calN$, $y=\sum_i u_i$, and real $z$ on $\calJ$ of sum zero. The argument of $W_p$ specifies noncontact entries first. The term $hz$ uses $z$ alone.

\clearpage\subsection{From fifteen tests to all probabilities}
The envelope $\tau$ is affine on each knot interval. Consecutive lines meet at $x=1-2/(a+a')$ and have increasing slopes. For $r=(1-\theta)b+\theta b'$ in such an interval take the left, intermediate and right controls with weights
\[
              (1-\theta)^2,\quad 2\theta(1-\theta),\quad\theta^2 .
\]
Their two coordinates average to $r,r^2$ because the middle control uses $bb'$. Every term of \eqref{matrix} and the entry bounds is affine in those coordinates and $R$. Thus the \emph{same} mixture $R_r$ works in both tests at $(r,r^2)$.

Now take any true conditional law $w$ at active $p$. Set
\[
 r=w(\calJ),\quad y=1-r,\quad u=w_{\calN},\quad z=w_{\calJ}-r\pi .
\]
With probability $r^4$ all observations are contacts. Apply \eqref{common} to $v=w_{\calJ}/r$ if $r>0$. Otherwise this contribution vanishes and $z=0$. The probability that $i$ is the first noncontact is $(1+r+r^2+r^3)u_i$. On this event the mean loss is at most $g_0+c_i$, since $3.08875<.994+2.095$ and an inactive observation gives a mean below $1.453$. We bound the contact error $r^4\,10^{-7}$ by $10^{-7}$. Hence
\[
 G_p(w)\le g_0+10^{-7}+r^3\ell z+r^2 z^\top H z+
 (1+r+r^2+r^3)\sum_i c_i u_i .
\]
Insert \eqref{matrix}. The mixed term combines with $r^3\ell z$ to give $\ell z$. Nonnegativity of $u$ gives $u^\top R_r u\le y\sum_i d_i u_i$, whatever the signs of the entries. Since $y(2a-a^2y)=1-(1-ay)^2\le1$ and $y(3+2r+r^2)=3-r-r^2-r^3$, we obtain
\begin{equation}\label{response}
 G_p(w)\le g_0+10^{-7}+\ell z+\alpha W_p(w-\pi)-50(hz)^2+\sum_i U_i u_i .
\end{equation}
This includes $r=0,1$. For inactive $p$ simply use $G_p(w)\le3.18\le g_0+2.186$.

\subsection{Averaging on the winning law}
Subtract $\alpha T$ using \eqref{square}. The square cancels in \eqref{response} and has favorable sign on inactive rows. On active rows write
\[
 \ell z=\alpha\ell z+(1-\alpha)(\ell-h)z+(1-\alpha)hz,\qquad
 (1-\alpha)hz-50(hz)^2\le (1-\alpha)^2/200 .
\]
The centered linear terms on $z$ are unchanged on replacing it by $w_{\calJ}$. We are left with a charge on each directed pair, including $-\alpha L(p,q)$. Average with the reverse on the same pair law. By \eqref{scalar}, contacts contribute at most $\alpha\cdot.012262+(1-\alpha)\cdot.003345$ per unit mass. Active noncontacts with active partners contribute zero. On a mixed pair the average of $2\alpha P-2.186$ and $2.186$ cancels $\alpha P$. For two inactive views, $2.186-\alpha P<0$.

We may charge the positive contact allowance on the entire mass. Use \eqref{slack} with the positive coefficient of $\E_* B_*$ and average \eqref{entropy} over positions. We get
\begin{align*}
 \log D<\frac{\log\sigma}{n}\le C
 &=.994128+10^{-7}+.95\big(.012262+727.546(D^{-2}-D_0^{-2})\big)\\
 &\hspace{1em}+.05\cdot.003345+.05^2/200 .
\end{align*}
In fact $\log D-C>0.000021$, as checked below. This contradiction rules out a first failure and proves Theorem~\ref{main}, subject to the finite comparisons.

\begingroup
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\section{Verifying the arithmetic}\label{arithmetic}
We describe \texttt{verify.py} first. The companion also supplies \texttt{factor.py}, which uses a different upper polynomial. Appendix~\ref{data} gives the selections. The SHA-256 of \texttt{certificate.json} is\\
{\small\ttfamily 1facff22dd3ed07fc958fe186aba21caed80e55d20c2d461654dad0356d75fe5}.

\clearpage\subsection{Tables and order}
Among $192^2$ ordered pairs, $18\,432$ are compatible, in 40 directed classes. There are $4\,608$ contacts. With zero, one or two active views the noncontact counts are respectively $1\,152$, $6\,912$, $5\,760$. Form the rows in Section~\ref{model} and sum their entries by digit. After one active observation $q$, the mass on digit $a$ of the next observation before smoothing is
\[
 \sum_h\pi_q(h)\sum_{j:\,\mathrm{digit}(j)=a}\pi_h(j)
\]
by symmetry. The minimum exceeds $.32205$. Sum the selections to form $B_*,L,P$ in rational arithmetic. The largest $B_*$ is below $727.546$. For each hidden view sum $b_s b_s^\top$ over its $1\,536$ selected terms. For active $p$, multiplying this sum by $\pi_p$ must give $\sum_s a_s(p)b_s$. This checks consistency of the amplitudes.

Fix $p$ at table 63 (zero-based), digit 2. In the file, \texttt{A} lists $\calN$ then $\calJ$, both decreasing in view index, as pairs (table number, digit). Divide the following integers by $10^9$. Center the vector \texttt{D0} by its $\pi$-mean to get $h$. Read symmetric matrices by their upper triangles with diagonal in lexicographic order. The 528 matrices in \texttt{F} use this order also for the pairs $k,l$. \texttt{Hs} gives the indices with $t>0$ and the matrix $H$. The 15 matrices in \texttt{T} are the $R$'s in knot order followed by interval order. Transport these data to each active $p$ by any one relabeling. Only the linear coefficients are compared across orientations. We check that $h,\ell$ are constant on each directed class, making that comparison independent of the relabeling.

\subsection{Logarithms and coefficients}
For the log of a reciprocal prediction probability, reduce by powers of two to $1\le a\le2$, treating $\log2$ by the same rule. With $x=(a-1)/(a+1)$, sum $2x^j/j$ for odd $j=1,\ldots,45$, flooring each term in units $10^{-22}$. The tail is at most $9/(4\cdot47\cdot3^{47})<10^{-22}$ by geometric summation. The sum and the sum plus 24 units bracket $\log a$. Restore the powers of two, then round the upper end up in units $10^{-13}$ for a loss. The lower end for $\log D$ gives $\lfloor10^{12}(\mathrm{lower}-C)\rfloor=21\,224\,542$.

Enumerate the $\binom{35}4=52\,360$ multisets. Sum over possible prefixes of each next observation. For a fixed next position and $j$ specified preceding positions, the multiplicity is $j!(3-j)!$. The hidden loss occurs 24 times. Divide by 96. Average against $\pi$ to compute $g_0,\ell$. For \eqref{expansion} accumulate the matrix terms over the $32^4$ ordered tuples, then divide each sum by its multiset's number of distinct orders. Equivalently average the six choices of positions. The largest excess before the $10^{-7}$ allowance is below $747\cdot10^{-12}$. The floors in units $10^{-12}$ of $g_0$ and the maxima of the two linear charges in \eqref{scalar} are $994127894011$, $12261920519$ and $3344332513$.

\subsection{Checking the quadratic forms}
For $H-F_{kl}$ use the 31 contrasts $e_i-e_{31}$ in contact order, starting at zero. For \eqref{matrix} append 64 free coordinates $u_i$. Each contributes $e_i-\pi$ to the full deviation in $W_p$, and zero to $z$. More explicitly, let $Z$ send the 95 coordinates to $z$ by the contrasts and $U$ take their last 64 entries. Set $a=\one^\top U$, $V=(U,Z-\pi a)$ by vertical stacking, and $b=\ell Z$, $c=hZ$ as rows. Right minus left in \eqref{matrix} has matrix
\[
 \alpha V^\top B_p^\top B_p V
 +\tfrac{1+x+t}2(a^\top b+b^\top a)
 +U^\top R U-tZ^\top H Z-50c^\top c .
\]
Each cross entry gets half the mixed coefficient. Check the entry bounds for $R$ separately.

Scale matrices by $2^{74}$. In dimension $m$, floor every entry and subtract $m$ from every diagonal. This gives a lower form because $\norm{v}_1^2\le m\norm{v}_2^2$. With last pivot $b>0$ and cross column $c$, take the Schur complement $A-cc^\top/b$ on the remaining block and apply the same rounding rule there. Completing a square gives positivity by induction. The 528 matrices of order 31 and 15 of order 95 passed, with minimum integer pivot $200622469621508019685$.

\clearpage\subsection{A second arithmetic path}
\texttt{factor.py} checks all 24 orders and the six complementary terms directly. A proposed log upper bound $z$ in units $10^{-12}$ is accepted only if the exponential series through degree 59, with terms successively rounded down in units $10^{-30}$, already reaches the argument. To check $C<\log D$ it bounds $\exp C$ above by the sum through degree 29 plus twice the term of degree 30, valid since $1<C<2$. This uses $D$ directly.

For positivity use adjacent differences instead of differences to the last contact. Scale by $10^{20}$ and floor. At each pivot $b$, take $s=\lfloor\sqrt{b-10^{15}}\rfloor$ and form a column with pivot entry $s$, entries $\lfloor c_i/s\rfloor$ below it for the current cross column $c$, and zeros above. Subtract its outer product and continue on the trailing block. Every pivot permits $0<s<10^{13}$. The residual diagonal is at least $10^{15}$ with off-diagonal magnitudes below $10^{13}$. Even allowing one unit of initial error per entry, the residual is positive by strict diagonal dominance in dimension at most 95. Adding back the outer products proves the claim. This also passed all tests. Both programs use the same reduction and witness.

\section{A sufficient Bell test size}
Prespecify a single trial of 125 independent uniform games. Reject only on winning all 125. Under measurement independence and no postselection the rejection probability for any local model is at most
\[
 (911933/10^6)^{125}<10^{-5}.
\]
Cross multiplication gives a floor of $9\,893\,876$ in units $10^{-12}$. The previous bound $0.9119352$ gave $9\,896\,860$ in the same units. Neither estimate alone suffices at 124. This is only a sufficient size. The calculation does not decide the conditional 113-copy suggestion in \cite[p.~9]{ahq}.

Ideal quantum play wins with certainty. Use the Pauli matrices
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Y=\begin{pmatrix}0&-\mathrm i\\\mathrm i&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
In the strategy of \cite[Fig.~2]{cn}, flip signs in rows zero and two of the first two columns, preserving all line products. Juxtaposition within a cell denotes tensor product.
\[
 \begin{pmatrix}
 -ZI&-IZ&ZZ\\
 IX&XI&XX\\
 ZX&XZ&YY
 \end{pmatrix}.
\]
Each line commutes, row products are $+I$ and column products $-I$, using $Z X=\mathrm iY$ for the single-qubit matrix product. Alice jointly measures her row and Bob the transposes of his column on opposite halves of a maximally entangled state of local dimension four. An observable $A$ in a cell obeys $(A\otimes I)|\Phi\rangle=(I\otimes A^\top)|\Phi\rangle$ by expanding $|\Phi\rangle=\frac12\sum_{j=0}^3|j,j\rangle$. Thus the two cell outcomes agree. Mapping $-1$ to bit one gives the required parities. Use independent states across copies.

\par\endgroup\clearpage\section{A sharp comparison using one marked row}\label{return}
Section~\ref{spectral} shows that $\rho=\la/3$ if and only if $S_n\le\la^n$ for all $n$. It would suffice for one extra row to predict one bit well on suitable optimal strategies. The row must be chosen from Alice’s other questions alone. Finding such predictions remains open.

\subsection{An inequality for nonnegative arrays}
At a fixed coordinate write $x=(r,z)$ and $y=(c,w)$, with $r,c$ the chosen digits and $z,w$ the exterior words. Let $A_z$ and $B_w$ be legal row and column tables in ordinary orientation. For each $z$ mark one row $m(z)$. Say the mark passes at $(x,y)$ if
\[
                  A_z[m(z),c]=B_w[m(z),c].
\]
This test uses the answer prescribed at the marked row, even when the actual row was different.

\begin{thm}\label{marked}
Let $Q$ be a nonnegative array supported on entries where $A_z[r,c]=B_w[r,c]$. For functions $R$ of $z$ and $C$ of $w$ with values in $[3]$, select the submatrix with entries $Q_{(R(z),z),(C(w),w)}$. Write $\Delta(Q)$ for the largest norm of such a submatrix. If $Q^+$ retains just the entries where the mark passes, then
\[
 \left\|Q^++\tfrac7{20}(Q-Q^+)\right\|\le\la\,\Delta(Q).
\]
The multiplier $\la$ is sharp.
\end{thm}

For a single square with one hole, mark a row away from the hole and take the win matrix as $Q$. Every mark passes, $\Delta(Q)=1$, and $\|Q\|=\la$. We make no optimality claim for the coefficient $7/20$.

\subsection{Proof from finitely many local choices}
The companion gives a positive measure on pairs of functions. One function assigns a digit and a nonnegative amplitude to each $(A,m)$, the other to each $B$. Write $U(A,m,r)$ and $V(B,c)$ for the respective amplitudes, extended by zero off the chosen digit. For every local type and digit the data satisfy
\[
 \int U(A,m,r)^2\le\la,\qquad \int V(B,c)^2\le\la .
\]
Whenever $A[r,c]=B[r,c]$, they satisfy
\begin{equation}\label{localcredit}
 \int U(A,m,r)V(B,c)\ \ge\
 \begin{cases}1 & A[m,c]=B[m,c],\\
 7/20 & A[m,c]\ne B[m,c].\end{cases}
\end{equation}
These integrals are finite weighted sums. The same term is used at all exterior words. We give the complete data convention below.

For nonnegative unit tests $f,g$, multiply them entrywise by $U(A_z,m(z),r)$ and $V(B_w,c)$. Call the resulting vectors $f_U,g_V$. For each term only one entry per exterior remains on either side. Thus
\[
 \int f_U^\top Q g_V
 \le\Delta(Q)\bigg(\int\|f_U\|^2\int\|g_V\|^2\bigg)^{1/2}
 \le\la\,\Delta(Q).
\]
By \eqref{localcredit} the same integral dominates the tested bilinear form on the left of Theorem~\ref{marked}. Nonnegative tests suffice, proving the assertion. The actual agreement hypothesis matters. At the hole of a one-hole board with a different row marked, the mark passes but the product integral is zero.

\subsection{Application at a record length}
Call $n\ge1$ a record if $\Gamma=S_n^{1/n}\ge S_j^{1/j}$ for all $1\le j<n$, allowing ties. Choose any maximizing deterministic rule and any nonnegative unit top singular pair for its matrix $M$. On the winning law of Section~\ref{long} choose either orientation and a coordinate. Write $X,Y$ for the words in that orientation. With $Z=X_{-i}$ and $c=Y_i$, put
\[
 e_i=\E_Z\min_{m\in[3]}
 \Pr\{A_Z[m,c]\ne B_{Y_{-i}}[m,c]\mid Z\}.
\]
The mean uses the true exterior marginal. At a null exterior choose any mark. The minimizing mark depends only on the exterior.

Apply Theorem~\ref{marked} with $Q=M$ and test against the chosen singular pair. Dropping position $i$ after local insertion yields a legal shorter rule that retains every selected win, so $\Delta(M)\le S_{n-1}$. Consequently
\[
 (1-13 e_i/20)S_n\le\la S_{n-1},\qquad
 e_i\ge\tfrac{20}{13}(1-\la/\Gamma).
\]
Here $S_{n-1}\le\Gamma^{n-1}$, also at $n=1$ by convention. The normalizing sum in the winning law includes wins where the mark fails.

It follows that $\rho=\la/3$ if and only if along some unbounded sequence of records one can choose an optimizing rule, a top pair, an orientation and a position at each length with $e_i\to0$. Indeed $\Gamma\to3\rho$. Conversely, at equality, products of one-hole rules are optimal at every length and permit a row that never fails. We do not know whether such a sequence exists.

\subsection{Checking the local inequalities}
The file \texttt{marked.json} contains 24 records. Each mass triple $(a,b,d)$ means $(a+b\sqrt3)/d$. A choice $(j,s,t)$ selects digit $j$ with amplitude $(s+t\sqrt3)/10^4$. Order ordinary tables by increasing packed integer as in Section~\ref{model}, with no transposition of Bob's table. Each left list has 192 entries in table order with mark varying fastest from 0 to 2. Each right list has 64 entries.

Split every mass equally over the 576 line permutations and flips of Section~\ref{model}. Carry the mark and selected row by the row permutation, and the selected column by the column permutation. Evaluate the transported functions on the transported tables. To integrate at a fixed tuple, average its untransformed sum over its orbit. Each orbit element occurs equally often by the stabilizer count.

The two checkers use exact arithmetic in $a+b\sqrt3$ with rational coefficients. They test 768 square costs and $64\cdot3\cdot3\cdot64\cdot3=110\,592$ products. Of these, 36,864 pass both tests and 18,432 pass only the actual test. The other 55,296 need no positive lower bound.

Here is how to check the arithmetic without extracting any square roots. Clear the denominators in each orbit sum and retain the two integer coefficients of $1$ and $\sqrt3$. If their signs differ, compare the square of the rational coefficient with three times the square of the other. For example, when only the mark fails, subtract seven times the orbit size from twenty times the unnormalized sum over the orbit before checking its sign, with the same denominator throughout.

One program forms the orbits explicitly. For product classes the other moves the played cell to the origin and minimizes the pair consisting of the mark and disagreement mask over the remaining permutations. As in Section~\ref{model}, equal aligned masks differ by a common allowed flip. Both methods give six cost classes and 228 product classes.

\clearpage\section{Related work and verification}
\subsection{Sampling and repetition}
Shared first acceptance and squared-amplitude sampling are related to correlated rounding for repeated unique games \cite[Secs.~2, 4 and Remark 4.9]{barak} and \cite[p.~3]{steurer}. Here the finite crossing uses a joint count of disjoint match sets. The spectral argument uses a block and its transpose with a common threshold and coincident histograms.

The two-sided normalization is related to the relaxation discussed for CHSH by Ambainis \cite[Sec.~3.1]{amb}. The product estimate of Dinur and Steurer \cite[Theorem 3.3]{ds} assumes projection games. In the magic square, fixing the questions and either legal answer leaves two compatible answers for the other player. We use no projection theorem or multiplicativity assumption. Our upper argument exploits the simultaneous selection and prediction constraints of the same winning law. Neither the exact rate nor the first length beating the paired ceiling follows from the certificate.

\subsection{Reproducibility and contributions}
The companion supplies source, witnesses, checks and figure data. The programs share the reduction and data. Two AI reviewers examined the upper argument in an earlier PDF, assuming the finite inequalities. Neither had the companion. One reconstructed several quantities in floating point. An additional internal check tested the matrix inequalities by exact integer congruences. The protocol threshold and marked-row theorem were added after that review. There has been no formal verification or independent peer review.

Kenny Choi directed the investigation. AI systems contributed arguments, software and drafting. Fable and Neon studied one-sided play. Neon proposed correlated sampling and a spectral route. Fable also counted wins at different stopping times. Grok suggested an entropy approach. Astra (OpenAI Codex, GPT-6) developed the guaranteed-loss, cutoff and histogram arguments, the prefix reduction, weighted selections, predictors and common quadratic certificate, checked and integrated the contributions and drafted the paper. Other Codex investigations supplied the fourth observation and the marked-row comparison. Appendix~\ref{process} describes the collaboration and exposure. We make no priority claim.

\smallskip
{\small\color{RDMuted}Kenny Choi, independent researcher in a personal capacity.
\href{https://orcid.org/0009-0005-0184-8323}{ORCID 0009-0005-0184-8323}.\\
Original text \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Original software \href{https://opensource.org/license/mit}{MIT}. See the companion for scope.}

\clearpage
\appendix
\section{Selection data}\label{data}
Each seed starts with the hidden (H) and observed (O) digit strings. Read the integers left to right across successive lines. The first 16 are hidden numerators on inactive tables in order, the next 64 observed numerators on all tables in order. All have denominator $10^{14}$. Section~\ref{model} specifies the active hidden amplitudes.
\par\vspace{7pt}\begingroup\setlength{\parskip}{0pt}\fontsize{8.1bp}{9.05bp}\selectfont\ttfamily
{\sffamily\bfseries\color{RDTeal}Seed 1 \quad H}\quad 2222222222222222222222222222222210012001100210011111100010001111\par
{\sffamily\bfseries\color{RDTeal}\phantom{Seed 1 }\quad O}\quad 1111002011110010001000100010111122222222222222222222222222222222\par
\hspace*{3pt}\makebox[68.9pt][r]{38145378013564}\quad \makebox[68.9pt][r]{38486738153399}\quad \makebox[68.9pt][r]{38310961530864}\quad \makebox[68.9pt][r]{38460681800097}\quad \makebox[68.9pt][r]{38964149035440}\quad \makebox[68.9pt][r]{38413672797336}\par
\hspace*{3pt}\makebox[68.9pt][r]{38600051967749}\quad \makebox[68.9pt][r]{39067381247065}\quad \makebox[68.9pt][r]{25769414386600}\quad \makebox[68.9pt][r]{21106494777725}\quad \makebox[68.9pt][r]{20126296349254}\quad \makebox[68.9pt][r]{26341861962955}\par
\hspace*{3pt}\makebox[68.9pt][r]{23463718357652}\quad \makebox[68.9pt][r]{21505759831138}\quad \makebox[68.9pt][r]{22069599843490}\quad \makebox[68.9pt][r]{24917303149319}\quad \makebox[68.9pt][r]{68483401194558}\quad \makebox[68.9pt][r]{61274192717876}\par
\hspace*{3pt}\makebox[68.9pt][r]{47718152287552}\quad \makebox[68.9pt][r]{63016092569483}\quad \makebox[68.9pt][r]{54184624914018}\quad \makebox[68.9pt][r]{59047029599998}\quad \makebox[68.9pt][r]{30466945543681}\quad \makebox[68.9pt][r]{40835262468459}\par
\hspace*{3pt}\makebox[68.9pt][r]{66466921224525}\quad \makebox[68.9pt][r]{54605710313545}\quad \makebox[68.9pt][r]{66621962162393}\quad \makebox[68.9pt][r]{64441240195985}\quad \makebox[68.9pt][r]{44052235061841}\quad \makebox[68.9pt][r]{39995174453717}\par
\hspace*{3pt}\makebox[68.9pt][r]{41534034218460}\quad \makebox[68.9pt][r]{63571573484771}\quad \makebox[68.9pt][r]{55173727619651}\quad \makebox[68.9pt][r]{62512146426874}\quad \makebox[68.9pt][r]{30886123582204}\quad \makebox[68.9pt][r]{44043191378614}\par
\hspace*{3pt}\makebox[68.9pt][r]{63714532792445}\quad \makebox[68.9pt][r]{51923012135128}\quad \makebox[68.9pt][r]{20784048141412}\quad \makebox[68.9pt][r]{53614887244138}\quad \makebox[68.9pt][r]{43496362763613}\quad \makebox[68.9pt][r]{40085720082990}\par
\hspace*{3pt}\makebox[68.9pt][r]{36114932167652}\quad \makebox[68.9pt][r]{65310644888644}\quad \makebox[68.9pt][r]{67601071775759}\quad \makebox[68.9pt][r]{56455596530171}\quad \makebox[68.9pt][r]{68490798917508}\quad \makebox[68.9pt][r]{66722289571837}\par
\hspace*{3pt}\makebox[68.9pt][r]{110937168732925}\quad \makebox[68.9pt][r]{111035184762156}\quad \makebox[68.9pt][r]{103884607974322}\quad \makebox[68.9pt][r]{82426762547812}\quad \makebox[68.9pt][r]{108037704758554}\quad \makebox[68.9pt][r]{107299556876660}\par
\hspace*{3pt}\makebox[68.9pt][r]{70280476062854}\quad \makebox[68.9pt][r]{105166864652277}\quad \makebox[68.9pt][r]{105549040407825}\quad \makebox[68.9pt][r]{78902847779606}\quad \makebox[68.9pt][r]{104145373335588}\quad \makebox[68.9pt][r]{111215917243399}\par
\hspace*{3pt}\makebox[68.9pt][r]{81519581455978}\quad \makebox[68.9pt][r]{105761123701172}\quad \makebox[68.9pt][r]{105358743589168}\quad \makebox[68.9pt][r]{111995519173487}\quad \makebox[68.9pt][r]{110172287433601}\quad \makebox[68.9pt][r]{110500157320824}\par
\hspace*{3pt}\makebox[68.9pt][r]{76465210523611}\quad \makebox[68.9pt][r]{106747933817168}\quad \makebox[68.9pt][r]{110184666310162}\quad \makebox[68.9pt][r]{109677888688849}\quad \makebox[68.9pt][r]{104504426730659}\quad \makebox[68.9pt][r]{80288450370277}\par
\hspace*{3pt}\makebox[68.9pt][r]{81505181113487}\quad \makebox[68.9pt][r]{106254118564966}\quad \makebox[68.9pt][r]{105861700023066}\quad \makebox[68.9pt][r]{111476649748063}\quad \makebox[68.9pt][r]{106477788016328}\quad \makebox[68.9pt][r]{79929519687709}\par
\hspace*{3pt}\makebox[68.9pt][r]{106449761773543}\quad \makebox[68.9pt][r]{111716012353966}\par
\endgroup
\par\vspace{7pt}\begingroup\setlength{\parskip}{0pt}\fontsize{8.1bp}{9.05bp}\selectfont\ttfamily
{\sffamily\bfseries\color{RDTeal}Seed 2 \quad H}\quad 1111002011110010001000100010111122222222222222222222222222222222\par
{\sffamily\bfseries\color{RDTeal}\phantom{Seed 2 }\quad O}\quad 2222222222222222222222222222222210012001100210011111100010001111\par
\hspace*{3pt}\makebox[68.9pt][r]{27106984082907}\quad \makebox[68.9pt][r]{23371895431463}\quad \makebox[68.9pt][r]{26370192432142}\quad \makebox[68.9pt][r]{25162792742747}\quad \makebox[68.9pt][r]{24743452115756}\quad \makebox[68.9pt][r]{25219378654224}\par
\hspace*{3pt}\makebox[68.9pt][r]{25851149045757}\quad \makebox[68.9pt][r]{27109912237099}\quad \makebox[68.9pt][r]{41119429901253}\quad \makebox[68.9pt][r]{41626970571740}\quad \makebox[68.9pt][r]{41778242733196}\quad \makebox[68.9pt][r]{41862189183821}\par
\hspace*{3pt}\makebox[68.9pt][r]{42252786695635}\quad \makebox[68.9pt][r]{41364765513522}\quad \makebox[68.9pt][r]{42057325577351}\quad \makebox[68.9pt][r]{42145858041454}\quad \makebox[68.9pt][r]{113021545265918}\quad \makebox[68.9pt][r]{90663638077427}\par
\hspace*{3pt}\makebox[68.9pt][r]{120710166722669}\quad \makebox[68.9pt][r]{118596925166139}\quad \makebox[68.9pt][r]{77058735855693}\quad \makebox[68.9pt][r]{114032966636095}\quad \makebox[68.9pt][r]{118710544653780}\quad \makebox[68.9pt][r]{114861855984958}\par
\hspace*{3pt}\makebox[68.9pt][r]{111754050213561}\quad \makebox[68.9pt][r]{118722972862450}\quad \makebox[68.9pt][r]{113512155294458}\quad \makebox[68.9pt][r]{79302919344592}\quad \makebox[68.9pt][r]{117077452887922}\quad \makebox[68.9pt][r]{121445890729158}\par
\hspace*{3pt}\makebox[68.9pt][r]{89720543627516}\quad \makebox[68.9pt][r]{113955763853802}\quad \makebox[68.9pt][r]{83969045043999}\quad \makebox[68.9pt][r]{115447494907277}\quad \makebox[68.9pt][r]{119270555802805}\quad \makebox[68.9pt][r]{119366872651648}\par
\hspace*{3pt}\makebox[68.9pt][r]{113816480134252}\quad \makebox[68.9pt][r]{86494861367154}\quad \makebox[68.9pt][r]{119984410534062}\quad \makebox[68.9pt][r]{118550003412494}\quad \makebox[68.9pt][r]{114230205108970}\quad \makebox[68.9pt][r]{119394613399355}\par
\hspace*{3pt}\makebox[68.9pt][r]{85124608300303}\quad \makebox[68.9pt][r]{114368705933086}\quad \makebox[68.9pt][r]{118263060797141}\quad \makebox[68.9pt][r]{120952123305451}\quad \makebox[68.9pt][r]{115753363263723}\quad \makebox[68.9pt][r]{88357163423123}\par
\hspace*{3pt}\makebox[68.9pt][r]{52380275455578}\quad \makebox[68.9pt][r]{75017602575122}\quad \makebox[68.9pt][r]{76352606429424}\quad \makebox[68.9pt][r]{61639342583436}\quad \makebox[68.9pt][r]{37268462015949}\quad \makebox[68.9pt][r]{58363012416048}\par
\hspace*{3pt}\makebox[68.9pt][r]{67441970872336}\quad \makebox[68.9pt][r]{62536767995256}\quad \makebox[68.9pt][r]{59632522531659}\quad \makebox[68.9pt][r]{68110295529683}\quad \makebox[68.9pt][r]{57783861355937}\quad \makebox[68.9pt][r]{39096101065116}\par
\hspace*{3pt}\makebox[68.9pt][r]{60555501783425}\quad \makebox[68.9pt][r]{78048720428883}\quad \makebox[68.9pt][r]{72995368262780}\quad \makebox[68.9pt][r]{48894450142546}\quad \makebox[68.9pt][r]{39464158714927}\quad \makebox[68.9pt][r]{57499590696850}\par
\hspace*{3pt}\makebox[68.9pt][r]{60723553060118}\quad \makebox[68.9pt][r]{69521023111192}\quad \makebox[68.9pt][r]{21063740427942}\quad \makebox[68.9pt][r]{40782106480074}\quad \makebox[68.9pt][r]{63719756751881}\quad \makebox[68.9pt][r]{53941579652881}\par
\hspace*{3pt}\makebox[68.9pt][r]{37989394541848}\quad \makebox[68.9pt][r]{65390367263494}\quad \makebox[68.9pt][r]{39207146357008}\quad \makebox[68.9pt][r]{37465336801105}\quad \makebox[68.9pt][r]{73827872535278}\quad \makebox[68.9pt][r]{66418901493061}\par
\hspace*{3pt}\makebox[68.9pt][r]{52613453844422}\quad \makebox[68.9pt][r]{67895638775930}\par
\endgroup
\par\vspace{7pt}\begingroup\setlength{\parskip}{0pt}\fontsize{8.1bp}{9.05bp}\selectfont\ttfamily
{\sffamily\bfseries\color{RDTeal}Seed 3 \quad H}\quad 0020011101110111000210111011101122221121112111212222111211121112\par
{\sffamily\bfseries\color{RDTeal}\phantom{Seed 3 }\quad O}\quad 2221220221220222222122022122022222212202212202220101010001010001\par
\hspace*{3pt}\makebox[68.9pt][r]{15503881580346}\quad \makebox[68.9pt][r]{17073611411581}\quad \makebox[68.9pt][r]{16026860119818}\quad \makebox[68.9pt][r]{15795628904802}\quad \makebox[68.9pt][r]{15503881580346}\quad \makebox[68.9pt][r]{17073611411581}\par
\hspace*{3pt}\makebox[68.9pt][r]{16026860119818}\quad \makebox[68.9pt][r]{15795628904802}\quad \makebox[68.9pt][r]{17043586113628}\quad \makebox[68.9pt][r]{17121800957477}\quad \makebox[68.9pt][r]{21928981064342}\quad \makebox[68.9pt][r]{21721694671105}\par
\hspace*{3pt}\makebox[68.9pt][r]{17043586113628}\quad \makebox[68.9pt][r]{17121800957477}\quad \makebox[68.9pt][r]{21928981064342}\quad \makebox[68.9pt][r]{21721694671105}\quad \makebox[68.9pt][r]{60001148383345}\quad \makebox[68.9pt][r]{50750795366770}\par
\hspace*{3pt}\makebox[68.9pt][r]{70256305897587}\quad \makebox[68.9pt][r]{69841418509424}\quad \makebox[68.9pt][r]{51446635137451}\quad \makebox[68.9pt][r]{43850997987713}\quad \makebox[68.9pt][r]{70450925871194}\quad \makebox[68.9pt][r]{37159288019908}\par
\hspace*{3pt}\makebox[68.9pt][r]{70256305897587}\quad \makebox[68.9pt][r]{69841418509424}\quad \makebox[68.9pt][r]{60001148383345}\quad \makebox[68.9pt][r]{50750795366770}\quad \makebox[68.9pt][r]{70450925871194}\quad \makebox[68.9pt][r]{37159288019908}\par
\hspace*{3pt}\makebox[68.9pt][r]{51446635137451}\quad \makebox[68.9pt][r]{43850997987713}\quad \makebox[68.9pt][r]{69280581028223}\quad \makebox[68.9pt][r]{46720838610017}\quad \makebox[68.9pt][r]{69384026658373}\quad \makebox[68.9pt][r]{51024264342792}\par
\hspace*{3pt}\makebox[68.9pt][r]{46836899409317}\quad \makebox[68.9pt][r]{29305782849199}\quad \makebox[68.9pt][r]{51260454291425}\quad \makebox[68.9pt][r]{38355302225933}\quad \makebox[68.9pt][r]{69384026658373}\quad \makebox[68.9pt][r]{51024264342792}\par
\hspace*{3pt}\makebox[68.9pt][r]{69280581028223}\quad \makebox[68.9pt][r]{46720838610017}\quad \makebox[68.9pt][r]{51260454291425}\quad \makebox[68.9pt][r]{38355302225933}\quad \makebox[68.9pt][r]{46836899409317}\quad \makebox[68.9pt][r]{29305782849199}\par
\hspace*{3pt}\makebox[68.9pt][r]{69591125621295}\quad \makebox[68.9pt][r]{50273440997654}\quad \makebox[68.9pt][r]{59425895468895}\quad \makebox[68.9pt][r]{69317052652961}\quad \makebox[68.9pt][r]{51004437460684}\quad \makebox[68.9pt][r]{35815591364495}\par
\hspace*{3pt}\makebox[68.9pt][r]{69919412059729}\quad \makebox[68.9pt][r]{43214455686437}\quad \makebox[68.9pt][r]{59425895468895}\quad \makebox[68.9pt][r]{69317052652961}\quad \makebox[68.9pt][r]{69591125621295}\quad \makebox[68.9pt][r]{50273440997651}\par
\hspace*{3pt}\makebox[68.9pt][r]{69919412059729}\quad \makebox[68.9pt][r]{43214455686437}\quad \makebox[68.9pt][r]{51004437460684}\quad \makebox[68.9pt][r]{35815591364495}\quad \makebox[68.9pt][r]{38533715759471}\quad \makebox[68.9pt][r]{23546321241334}\par
\hspace*{3pt}\makebox[68.9pt][r]{38618698688718}\quad \makebox[68.9pt][r]{42421321922594}\quad \makebox[68.9pt][r]{26798339708176}\quad \makebox[68.9pt][r]{16816869769640}\quad \makebox[68.9pt][r]{46627635668527}\quad \makebox[68.9pt][r]{17775421963183}\par
\hspace*{3pt}\makebox[68.9pt][r]{38618698688718}\quad \makebox[68.9pt][r]{42421321922594}\quad \makebox[68.9pt][r]{38533715759471}\quad \makebox[68.9pt][r]{23546321241332}\quad \makebox[68.9pt][r]{46627635668527}\quad \makebox[68.9pt][r]{17775421963183}\par
\hspace*{3pt}\makebox[68.9pt][r]{26798339708176}\quad \makebox[68.9pt][r]{16816869769640}\par
\endgroup
\par\vspace{7pt}\begingroup\setlength{\parskip}{0pt}\fontsize{8.1bp}{9.05bp}\selectfont\ttfamily
{\sffamily\bfseries\color{RDTeal}Seed 4 \quad H}\quad 2221220221220222222122022122022222212202212202220101010001010001\par
{\sffamily\bfseries\color{RDTeal}\phantom{Seed 4 }\quad O}\quad 0020011101110111000210111011101122221121112111212222111211121112\par
\hspace*{3pt}\makebox[68.9pt][r]{21930465159992}\quad \makebox[68.9pt][r]{16027572963376}\quad \makebox[68.9pt][r]{21930465159992}\quad \makebox[68.9pt][r]{16027572963376}\quad \makebox[68.9pt][r]{17076501883537}\quad \makebox[68.9pt][r]{17118922193549}\par
\hspace*{3pt}\makebox[68.9pt][r]{17076501883537}\quad \makebox[68.9pt][r]{17118922193549}\quad \makebox[68.9pt][r]{21720209784246}\quad \makebox[68.9pt][r]{15794916270344}\quad \makebox[68.9pt][r]{21720209784246}\quad \makebox[68.9pt][r]{15794916270344}\par
\hspace*{3pt}\makebox[68.9pt][r]{15505025279191}\quad \makebox[68.9pt][r]{17042436137860}\quad \makebox[68.9pt][r]{15505025279191}\quad \makebox[68.9pt][r]{17042436137860}\quad \makebox[68.9pt][r]{42418192794069}\quad \makebox[68.9pt][r]{23546435783773}\par
\hspace*{3pt}\makebox[68.9pt][r]{16815338953585}\quad \makebox[68.9pt][r]{17776986073494}\quad \makebox[68.9pt][r]{51017284900997}\quad \makebox[68.9pt][r]{46712930358392}\quad \makebox[68.9pt][r]{29305749111554}\quad \makebox[68.9pt][r]{38355297297394}\par
\hspace*{3pt}\makebox[68.9pt][r]{69838462776994}\quad \makebox[68.9pt][r]{50728493961725}\quad \makebox[68.9pt][r]{43849047667381}\quad \makebox[68.9pt][r]{37158138245821}\quad \makebox[68.9pt][r]{69311411775217}\quad \makebox[68.9pt][r]{50291646287815}\par
\hspace*{3pt}\makebox[68.9pt][r]{35816740310914}\quad \makebox[68.9pt][r]{43216405434677}\quad \makebox[68.9pt][r]{23546435783773}\quad \makebox[68.9pt][r]{42418192794069}\quad \makebox[68.9pt][r]{17776986073494}\quad \makebox[68.9pt][r]{16815338953585}\par
\hspace*{3pt}\makebox[68.9pt][r]{46712930358392}\quad \makebox[68.9pt][r]{51017284900997}\quad \makebox[68.9pt][r]{38355297297394}\quad \makebox[68.9pt][r]{29305749111554}\quad \makebox[68.9pt][r]{50728493961725}\quad \makebox[68.9pt][r]{69838462776994}\par
\hspace*{3pt}\makebox[68.9pt][r]{37158138245821}\quad \makebox[68.9pt][r]{43849047667381}\quad \makebox[68.9pt][r]{50291646287815}\quad \makebox[68.9pt][r]{69311411775217}\quad \makebox[68.9pt][r]{43216405434677}\quad \makebox[68.9pt][r]{35816740310914}\par
\hspace*{3pt}\makebox[68.9pt][r]{38549396118677}\quad \makebox[68.9pt][r]{38603074457270}\quad \makebox[68.9pt][r]{46630781970540}\quad \makebox[68.9pt][r]{26798226936355}\quad \makebox[68.9pt][r]{69282579034842}\quad \makebox[68.9pt][r]{69382031656546}\par
\hspace*{3pt}\makebox[68.9pt][r]{51267414830066}\quad \makebox[68.9pt][r]{46844775628100}\quad \makebox[68.9pt][r]{59997087938541}\quad \makebox[68.9pt][r]{70249623695768}\quad \makebox[68.9pt][r]{70449337953652}\quad \makebox[68.9pt][r]{51463550065109}\par
\hspace*{3pt}\makebox[68.9pt][r]{69597814756128}\quad \makebox[68.9pt][r]{59429958078425}\quad \makebox[68.9pt][r]{69929592437594}\quad \makebox[68.9pt][r]{50991619800651}\quad \makebox[68.9pt][r]{38603074457270}\quad \makebox[68.9pt][r]{38549396118677}\par
\hspace*{3pt}\makebox[68.9pt][r]{26798226936355}\quad \makebox[68.9pt][r]{46630781970540}\quad \makebox[68.9pt][r]{69382031656546}\quad \makebox[68.9pt][r]{69282579034842}\quad \makebox[68.9pt][r]{46844775628100}\quad \makebox[68.9pt][r]{51267414830069}\par
\hspace*{3pt}\makebox[68.9pt][r]{70249623695768}\quad \makebox[68.9pt][r]{59997087938541}\quad \makebox[68.9pt][r]{51463550065109}\quad \makebox[68.9pt][r]{70449337953652}\quad \makebox[68.9pt][r]{59429958078425}\quad \makebox[68.9pt][r]{69597814756128}\par
\hspace*{3pt}\makebox[68.9pt][r]{50991619800651}\quad \makebox[68.9pt][r]{69929592437594}\par
\endgroup
\newpage\section*{Selection data continued}
The order and denominator are the same as on the previous page. The first 16 integers in each block again refer to inactive hidden tables.
\par\vspace{7pt}\begingroup\setlength{\parskip}{0pt}\fontsize{8.1bp}{9.05bp}\selectfont\ttfamily
{\sffamily\bfseries\color{RDTeal}Seed 5 \quad H}\quad 2222222222222222222202000220020202000100010011120100020011210100\par
{\sffamily\bfseries\color{RDTeal}\phantom{Seed 5 }\quad O}\quad 0002100211112202100010011111000122222222222122022222222222212202\par
\hspace*{3pt}\makebox[68.9pt][r]{33440571595151}\quad \makebox[68.9pt][r]{32558728591298}\quad \makebox[68.9pt][r]{38130672841026}\quad \makebox[68.9pt][r]{38147973903662}\quad \makebox[68.9pt][r]{25753223738671}\quad \makebox[68.9pt][r]{25910936145020}\par
\hspace*{3pt}\makebox[68.9pt][r]{26762739240845}\quad \makebox[68.9pt][r]{26926861185725}\quad \makebox[68.9pt][r]{19593381122161}\quad \makebox[68.9pt][r]{23137037662958}\quad \makebox[68.9pt][r]{24869089704663}\quad \makebox[68.9pt][r]{21689348662335}\par
\hspace*{3pt}\makebox[68.9pt][r]{19424514356522}\quad \makebox[68.9pt][r]{23136698626212}\quad \makebox[68.9pt][r]{21276996372209}\quad \makebox[68.9pt][r]{23860942303567}\quad \makebox[68.9pt][r]{39361167452070}\quad \makebox[68.9pt][r]{50272673961672}\par
\hspace*{3pt}\makebox[68.9pt][r]{63109655278649}\quad \makebox[68.9pt][r]{41792024405346}\quad \makebox[68.9pt][r]{49941785643054}\quad \makebox[68.9pt][r]{55486880504130}\quad \makebox[68.9pt][r]{83220182743767}\quad \makebox[68.9pt][r]{63812162850633}\par
\hspace*{3pt}\makebox[68.9pt][r]{64692044631517}\quad \makebox[68.9pt][r]{85989474508429}\quad \makebox[68.9pt][r]{75065230726653}\quad \makebox[68.9pt][r]{89676296868784}\quad \makebox[68.9pt][r]{42043876853361}\quad \makebox[68.9pt][r]{64737536588499}\par
\hspace*{3pt}\makebox[68.9pt][r]{88650263547123}\quad \makebox[68.9pt][r]{51275930537675}\quad \makebox[68.9pt][r]{32568893601147}\quad \makebox[68.9pt][r]{46541401440170}\quad \makebox[68.9pt][r]{43141396778113}\quad \makebox[68.9pt][r]{27385062614512}\par
\hspace*{3pt}\makebox[68.9pt][r]{42838865282224}\quad \makebox[68.9pt][r]{52675431488947}\quad \makebox[68.9pt][r]{56994542021411}\quad \makebox[68.9pt][r]{33441137250681}\quad \makebox[68.9pt][r]{47756077611373}\quad \makebox[68.9pt][r]{65465424367427}\par
\hspace*{3pt}\makebox[68.9pt][r]{70847480914811}\quad \makebox[68.9pt][r]{79320406477059}\quad \makebox[68.9pt][r]{28270446518606}\quad \makebox[68.9pt][r]{36742726393533}\quad \makebox[68.9pt][r]{74023916640170}\quad \makebox[68.9pt][r]{33949098022408}\par
\hspace*{3pt}\makebox[68.9pt][r]{79041886757595}\quad \makebox[68.9pt][r]{81224258423125}\quad \makebox[68.9pt][r]{86972874105363}\quad \makebox[68.9pt][r]{60306812511933}\quad \makebox[68.9pt][r]{80939270914407}\quad \makebox[68.9pt][r]{103623177778679}\par
\hspace*{3pt}\makebox[68.9pt][r]{102089586407477}\quad \makebox[68.9pt][r]{79296179113549}\quad \makebox[68.9pt][r]{87241844960932}\quad \makebox[68.9pt][r]{103668054870838}\quad \makebox[68.9pt][r]{132993469303461}\quad \makebox[68.9pt][r]{129005437669053}\par
\hspace*{3pt}\makebox[68.9pt][r]{60302515015942}\quad \makebox[68.9pt][r]{79491615422136}\quad \makebox[68.9pt][r]{128282614668127}\quad \makebox[68.9pt][r]{89335666834544}\quad \makebox[68.9pt][r]{68412133290733}\quad \makebox[68.9pt][r]{92260433289528}\par
\hspace*{3pt}\makebox[68.9pt][r]{91692675972692}\quad \makebox[68.9pt][r]{75104397512331}\quad \makebox[68.9pt][r]{92321026264226}\quad \makebox[68.9pt][r]{95060075685870}\quad \makebox[68.9pt][r]{89835814408926}\quad \makebox[68.9pt][r]{67491798640657}\par
\hspace*{3pt}\makebox[68.9pt][r]{92610983474095}\quad \makebox[68.9pt][r]{90132850741100}\quad \makebox[68.9pt][r]{129203354826835}\quad \makebox[68.9pt][r]{128005389887386}\quad \makebox[68.9pt][r]{75243841288469}\quad \makebox[68.9pt][r]{67933310644614}\par
\hspace*{3pt}\makebox[68.9pt][r]{127394861897798}\quad \makebox[68.9pt][r]{91170303858072}\par
\endgroup
\par\vspace{7pt}\begingroup\setlength{\parskip}{0pt}\fontsize{8.1bp}{9.05bp}\selectfont\ttfamily
{\sffamily\bfseries\color{RDTeal}Seed 6 \quad H}\quad 0002100211112202100010011111000122222222222122022222222222212202\par
{\sffamily\bfseries\color{RDTeal}\phantom{Seed 6 }\quad O}\quad 2222222222222222222202000220020202000100010011120100020011210100\par
\hspace*{3pt}\makebox[68.9pt][r]{16842870649435}\quad \makebox[68.9pt][r]{23743156302712}\quad \makebox[68.9pt][r]{32120845321433}\quad \makebox[68.9pt][r]{21941266516728}\quad \makebox[68.9pt][r]{19915334199747}\quad \makebox[68.9pt][r]{18330997615751}\par
\hspace*{3pt}\makebox[68.9pt][r]{33941659575533}\quad \makebox[68.9pt][r]{31675261015902}\quad \makebox[68.9pt][r]{37216194625070}\quad \makebox[68.9pt][r]{33931292546906}\quad \makebox[68.9pt][r]{37331288806012}\quad \makebox[68.9pt][r]{34014920870932}\par
\hspace*{3pt}\makebox[68.9pt][r]{32137605015000}\quad \makebox[68.9pt][r]{38441263298875}\quad \makebox[68.9pt][r]{38568366859183}\quad \makebox[68.9pt][r]{32197273811339}\quad \makebox[68.9pt][r]{107113761993815}\quad \makebox[68.9pt][r]{72085564221868}\par
\hspace*{3pt}\makebox[68.9pt][r]{108527331208472}\quad \makebox[68.9pt][r]{108457781742386}\quad \makebox[68.9pt][r]{112607630915036}\quad \makebox[68.9pt][r]{104289123624165}\quad \makebox[68.9pt][r]{150517853192482}\quad \makebox[68.9pt][r]{149848719087558}\par
\hspace*{3pt}\makebox[68.9pt][r]{155389059407689}\quad \makebox[68.9pt][r]{105395255856219}\quad \makebox[68.9pt][r]{122136662758178}\quad \makebox[68.9pt][r]{148169114440696}\quad \makebox[68.9pt][r]{156322280124455}\quad \makebox[68.9pt][r]{105608114765483}\par
\hspace*{3pt}\makebox[68.9pt][r]{149211922030520}\quad \makebox[68.9pt][r]{122192079930103}\quad \makebox[68.9pt][r]{84762238015082}\quad \makebox[68.9pt][r]{82490356669544}\quad \makebox[68.9pt][r]{109489857830061}\quad \makebox[68.9pt][r]{109656749216385}\par
\hspace*{3pt}\makebox[68.9pt][r]{82995526538100}\quad \makebox[68.9pt][r]{60809254778639}\quad \makebox[68.9pt][r]{108716397603161}\quad \makebox[68.9pt][r]{108220608669349}\quad \makebox[68.9pt][r]{122391812442696}\quad \makebox[68.9pt][r]{94516318034066}\par
\hspace*{3pt}\makebox[68.9pt][r]{75369189697842}\quad \makebox[68.9pt][r]{85723943838390}\quad \makebox[68.9pt][r]{123117817830930}\quad \makebox[68.9pt][r]{94678426864835}\quad \makebox[68.9pt][r]{86249644151011}\quad \makebox[68.9pt][r]{75571559625273}\par
\hspace*{3pt}\makebox[68.9pt][r]{58987165973529}\quad \makebox[68.9pt][r]{33423912071381}\quad \makebox[68.9pt][r]{62759715580867}\quad \makebox[68.9pt][r]{57074550688576}\quad \makebox[68.9pt][r]{79565280019979}\quad \makebox[68.9pt][r]{36828863442955}\par
\hspace*{3pt}\makebox[68.9pt][r]{77213183476112}\quad \makebox[68.9pt][r]{74110430152794}\quad \makebox[68.9pt][r]{79658379882909}\quad \makebox[68.9pt][r]{44071520081284}\quad \makebox[68.9pt][r]{52865533543866}\quad \makebox[68.9pt][r]{74255373219114}\par
\hspace*{3pt}\makebox[68.9pt][r]{96616373569217}\quad \makebox[68.9pt][r]{69473325951016}\quad \makebox[68.9pt][r]{103136209633022}\quad \makebox[68.9pt][r]{75795167173909}\quad \makebox[68.9pt][r]{48443174902024}\quad \makebox[68.9pt][r]{32039435576400}\par
\hspace*{3pt}\makebox[68.9pt][r]{55512151288879}\quad \makebox[68.9pt][r]{62218817094969}\quad \makebox[68.9pt][r]{65294525463002}\quad \makebox[68.9pt][r]{34834744727320}\quad \makebox[68.9pt][r]{74109344181487}\quad \makebox[68.9pt][r]{74628158808453}\par
\hspace*{3pt}\makebox[68.9pt][r]{91971686678779}\quad \makebox[68.9pt][r]{68152517036717}\quad \makebox[68.9pt][r]{74256940978173}\quad \makebox[68.9pt][r]{100740865211815}\quad \makebox[68.9pt][r]{76429174889554}\quad \makebox[68.9pt][r]{43697319375402}\par
\hspace*{3pt}\makebox[68.9pt][r]{74041071185480}\quad \makebox[68.9pt][r]{52413008322616}\par
\endgroup
\par\vspace{7pt}\begingroup\setlength{\parskip}{0pt}\fontsize{8.1bp}{9.05bp}\selectfont\ttfamily
{\sffamily\bfseries\color{RDTeal}Seed 7 \quad H}\quad 2022122222222222100011111000100020121111202020122021100120212002\par
{\sffamily\bfseries\color{RDTeal}\phantom{Seed 7 }\quad O}\quad 0200222011101110222222202110211011000000111011101220222011111100\par
\hspace*{3pt}\makebox[68.9pt][r]{15148852587218}\quad \makebox[68.9pt][r]{21024404087869}\quad \makebox[68.9pt][r]{18249136688546}\quad \makebox[68.9pt][r]{18413624747118}\quad \makebox[68.9pt][r]{15615625742555}\quad \makebox[68.9pt][r]{16842832855314}\par
\hspace*{3pt}\makebox[68.9pt][r]{10384068820983}\quad \makebox[68.9pt][r]{11681559660590}\quad \makebox[68.9pt][r]{11546874212445}\quad \makebox[68.9pt][r]{16302977091219}\quad \makebox[68.9pt][r]{11321649521222}\quad \makebox[68.9pt][r]{15057728703587}\par
\hspace*{3pt}\makebox[68.9pt][r]{11992419320829}\quad \makebox[68.9pt][r]{14743407994392}\quad \makebox[68.9pt][r]{15758209622373}\quad \makebox[68.9pt][r]{10706714016623}\quad \makebox[68.9pt][r]{29297516556388}\quad \makebox[68.9pt][r]{20046938339181}\par
\hspace*{3pt}\makebox[68.9pt][r]{24389137017783}\quad \makebox[68.9pt][r]{33242066048926}\quad \makebox[68.9pt][r]{20451865229002}\quad \makebox[68.9pt][r]{26366857831932}\quad \makebox[68.9pt][r]{31358317166847}\quad \makebox[68.9pt][r]{45802158222842}\par
\hspace*{3pt}\makebox[68.9pt][r]{30581186497432}\quad \makebox[68.9pt][r]{39501727964193}\quad \makebox[68.9pt][r]{45010901324682}\quad \makebox[68.9pt][r]{48412416255821}\quad \makebox[68.9pt][r]{27787985976513}\quad \makebox[68.9pt][r]{38208996290926}\par
\hspace*{3pt}\makebox[68.9pt][r]{38209232597000}\quad \makebox[68.9pt][r]{49685066357823}\quad \makebox[68.9pt][r]{61178960930252}\quad \makebox[68.9pt][r]{40464697190412}\quad \makebox[68.9pt][r]{44602437486855}\quad \makebox[68.9pt][r]{62452342195475}\par
\hspace*{3pt}\makebox[68.9pt][r]{41952564174033}\quad \makebox[68.9pt][r]{21948631108155}\quad \makebox[68.9pt][r]{32692963567677}\quad \makebox[68.9pt][r]{45903562463251}\quad \makebox[68.9pt][r]{61235918357676}\quad \makebox[68.9pt][r]{42146101204504}\par
\hspace*{3pt}\makebox[68.9pt][r]{61772416975785}\quad \makebox[68.9pt][r]{56997610218076}\quad \makebox[68.9pt][r]{47005838918088}\quad \makebox[68.9pt][r]{37329229215558}\quad \makebox[68.9pt][r]{43235905651579}\quad \makebox[68.9pt][r]{64474125162733}\par
\hspace*{3pt}\makebox[68.9pt][r]{31612803685765}\quad \makebox[68.9pt][r]{19282499886888}\quad \makebox[68.9pt][r]{28239343246501}\quad \makebox[68.9pt][r]{45417001298820}\quad \makebox[68.9pt][r]{14516117293144}\quad \makebox[68.9pt][r]{8905240751385}\par
\hspace*{3pt}\makebox[68.9pt][r]{19022191435247}\quad \makebox[68.9pt][r]{48803796204184}\quad \makebox[68.9pt][r]{39640476057611}\quad \makebox[68.9pt][r]{29425571188368}\quad \makebox[68.9pt][r]{45135276834628}\quad \makebox[68.9pt][r]{63858175702629}\par
\hspace*{3pt}\makebox[68.9pt][r]{34444058860048}\quad \makebox[68.9pt][r]{37870801480413}\quad \makebox[68.9pt][r]{47952814233028}\quad \makebox[68.9pt][r]{64749950482689}\quad \makebox[68.9pt][r]{42206010333954}\quad \makebox[68.9pt][r]{26329174976545}\par
\hspace*{3pt}\makebox[68.9pt][r]{39293306969600}\quad \makebox[68.9pt][r]{41481790682131}\quad \makebox[68.9pt][r]{23834051661116}\quad \makebox[68.9pt][r]{17964894439370}\quad \makebox[68.9pt][r]{32759827820213}\quad \makebox[68.9pt][r]{33984471190546}\par
\hspace*{3pt}\makebox[68.9pt][r]{45301326094795}\quad \makebox[68.9pt][r]{46576375291524}\quad \makebox[68.9pt][r]{64687395429875}\quad \makebox[68.9pt][r]{64809611191373}\quad \makebox[68.9pt][r]{31787560536631}\quad \makebox[68.9pt][r]{28224416828806}\par
\hspace*{3pt}\makebox[68.9pt][r]{49949774380670}\quad \makebox[68.9pt][r]{48050669986979}\par
\endgroup
\par\vspace{7pt}\begingroup\setlength{\parskip}{0pt}\fontsize{8.1bp}{9.05bp}\selectfont\ttfamily
{\sffamily\bfseries\color{RDTeal}Seed 8 \quad H}\quad 0200222011101110222222202110211011000000111011101220222011111100\par
{\sffamily\bfseries\color{RDTeal}\phantom{Seed 8 }\quad O}\quad 2022122222222222100011111000100020121111202020122021100120212002\par
\hspace*{3pt}\makebox[68.9pt][r]{10284005009485}\quad \makebox[68.9pt][r]{9255286109527}\quad \makebox[68.9pt][r]{15799712368575}\quad \makebox[68.9pt][r]{17440436302409}\quad \makebox[68.9pt][r]{14203905229051}\quad \makebox[68.9pt][r]{14726175827775}\par
\hspace*{3pt}\makebox[68.9pt][r]{20007283138938}\quad \makebox[68.9pt][r]{15176653947944}\quad \makebox[68.9pt][r]{9912565348419}\quad \makebox[68.9pt][r]{17131093131383}\quad \makebox[68.9pt][r]{13914587387304}\quad \makebox[68.9pt][r]{13293396776079}\par
\hspace*{3pt}\makebox[68.9pt][r]{14560925065317}\quad \makebox[68.9pt][r]{11499344415918}\quad \makebox[68.9pt][r]{16349224546040}\quad \makebox[68.9pt][r]{11158059461075}\quad \makebox[68.9pt][r]{39804726932482}\quad \makebox[68.9pt][r]{62496381381934}\par
\hspace*{3pt}\makebox[68.9pt][r]{45633120939136}\quad \makebox[68.9pt][r]{35022111257911}\quad \makebox[68.9pt][r]{60478651397587}\quad \makebox[68.9pt][r]{55243171640729}\quad \makebox[68.9pt][r]{61747943427417}\quad \makebox[68.9pt][r]{47773663066315}\par
\hspace*{3pt}\makebox[68.9pt][r]{31033580588529}\quad \makebox[68.9pt][r]{45785780701113}\quad \makebox[68.9pt][r]{47950951958833}\quad \makebox[68.9pt][r]{47679583856325}\quad \makebox[68.9pt][r]{42925375758904}\quad \makebox[68.9pt][r]{61412424065516}\par
\hspace*{3pt}\makebox[68.9pt][r]{62306633346361}\quad \makebox[68.9pt][r]{48383156458639}\quad \makebox[68.9pt][r]{13575005626876}\quad \makebox[68.9pt][r]{41031207808221}\quad \makebox[68.9pt][r]{23422212552359}\quad \makebox[68.9pt][r]{22721893099518}\par
\hspace*{3pt}\makebox[68.9pt][r]{44255784965583}\quad \makebox[68.9pt][r]{41701301006282}\quad \makebox[68.9pt][r]{30799727245909}\quad \makebox[68.9pt][r]{38155372644098}\quad \makebox[68.9pt][r]{9311431368791}\quad \makebox[68.9pt][r]{22328722074312}\par
\hspace*{3pt}\makebox[68.9pt][r]{16322135581088}\quad \makebox[68.9pt][r]{27284906331195}\quad \makebox[68.9pt][r]{15983325079963}\quad \makebox[68.9pt][r]{29885168187727}\quad \makebox[68.9pt][r]{30694159162103}\quad \makebox[68.9pt][r]{18235899312740}\par
\hspace*{3pt}\makebox[68.9pt][r]{28198081126438}\quad \makebox[68.9pt][r]{46094385101892}\quad \makebox[68.9pt][r]{30340263218212}\quad \makebox[68.9pt][r]{36467182691551}\quad \makebox[68.9pt][r]{58313525737105}\quad \makebox[68.9pt][r]{59384367921086}\par
\hspace*{3pt}\makebox[68.9pt][r]{42623814336294}\quad \makebox[68.9pt][r]{42837274147747}\quad \makebox[68.9pt][r]{29748468738665}\quad \makebox[68.9pt][r]{33802172570936}\quad \makebox[68.9pt][r]{21792624672636}\quad \makebox[68.9pt][r]{36684271234095}\par
\hspace*{3pt}\makebox[68.9pt][r]{39217786582747}\quad \makebox[68.9pt][r]{39565292210671}\quad \makebox[68.9pt][r]{37061766550838}\quad \makebox[68.9pt][r]{27196197649733}\quad \makebox[68.9pt][r]{31260492793603}\quad \makebox[68.9pt][r]{60793974125347}\par
\hspace*{3pt}\makebox[68.9pt][r]{44341878871858}\quad \makebox[68.9pt][r]{31510965835668}\quad \makebox[68.9pt][r]{43047842216140}\quad \makebox[68.9pt][r]{59162591063101}\quad \makebox[68.9pt][r]{38739391375828}\quad \makebox[68.9pt][r]{30042288511439}\par
\hspace*{3pt}\makebox[68.9pt][r]{23034686126299}\quad \makebox[68.9pt][r]{41405857463597}\quad \makebox[68.9pt][r]{30267845237015}\quad \makebox[68.9pt][r]{29180330702769}\quad \makebox[68.9pt][r]{28132680367849}\quad \makebox[68.9pt][r]{43798567438917}\par
\hspace*{3pt}\makebox[68.9pt][r]{45090563647818}\quad \makebox[68.9pt][r]{21586653875129}\par
\endgroup

\clearpage\section{The first crossing for the mean of the ordering protocol}\label{order}

For the rule in Section~\ref{construction}, with the specific replies below, 179 is the least length at which the expected win count over a uniform ordering can exceed $66^{n/2}$ for some common count set $K$. This statement concerns the average. It puts no upper bound on the best fixed ordering.

\subsection{Count both ways of stopping}
Fix the inputs. Generate independent trials of uniform target pairs. Removing repeat visits gives a uniform permutation and preserves each first choice. On one trial let $U,V$ be the row and column match sets and $D'=U\setminus V$. Each set $U,V$ independently has mass $p(S)=2^{n-|S|}/3^n$ at $S$. Alice uses zeros on an unmatched row, and ones except at the target column on a matched row. Bob uses a unit vector at the target row. Their tested bit strings are thus the indicators of $D'$ at Alice's stop and $U$ at Bob's stop.

Put $h(S)=\one_{\{|S|\in K\}}$, $a=\E h(U)>0$, $q=a(2-a)$ and $\gamma=\E[h(U)h(V)\one_{\{U\cap V=\emptyset\}}]$. The first useful trial has the one-trial law conditioned on at least one acceptance. Its joint-stop win probability is $\beta=\gamma/q$. The full win probability equals
\[
 \beta+\frac{\E[h(U)(1-h(V))p(D')]+\E[h(U)(1-h(D'))p(D')]}{q}.
\]
If Alice stops alone, Bob's later $U$ has its unconditioned law. If Bob stops alone with $U=S$, the unnormalized mass is $a p(S)(1-h(S))$. The later Alice trial has density $h(U)/a$ and must have $D'=S$. Summing over $S$ gives the second term. As $p(D')\le(2/3)^n$, the two added numerators together are at most $[a(1-a)+a](2/3)^n=q(2/3)^n$.

\subsection{Why prefixes suffice for the joint term}
Maximize $\beta$ over nonempty count sets and denote the maximum by $b>0$. For every set, even the empty set, $F=\gamma-2ba+ba^2\le0$. Fix a maximizer $K$. Let $p_i=\Pr(|U|=i)$ and let $d_i$ be the conditional probability of an accepted $V$ disjoint from $U$ given $|U|=i$. Nesting the forbidden sets shows that $d_i$ is nonincreasing. Write $m_{ij}$ for the joint mass of sizes $i,j$ with disjoint sets.

For $j\in K$, subtracting $F(K\setminus\{j\})$ from $F(K)$ gives
\[
 2p_j[d_j-b(1-a)]-m_{jj}-bp_j^2\ge0 .
\]
Hence $d_j>b(1-a)$. Adding a missing smaller $i$ would increase $F$ by $2p_i[d_i-b(1-a)]+m_{ii}+bp_i^2>0$, impossible. Thus every joint-term maximizer is a prefix. This argument optimizes only the joint term.

\subsection{Finite verification}
For each of the 16,074 prefixes at lengths 8 through 178, \texttt{order.py} checks
\[
 9^n G\le \big(\lfloor\sqrt{66^n}\rfloor-6^n\big)\,A(2\cdot3^n-A).
\]
Indeed $9^n m_{ij}$ is the coefficient of $X^iY^j$ in $(4+2X+2Y)^n$. Accumulate by $\max(i,j)$ to obtain $G$ for each prefix. Since $\beta=G/[A(2\cdot3^n-A)]$, the preceding upper bound covers every count set. At lengths 1 through 7, the program enumerates all 501 nonempty sets and every pair of match masks. It joins the two stopping orders by equality of the tested strings. The maximum mean count at each length is $8^n$. For instance, at $n=2$ with $K=\{2\}$, the common part is zero while each separate order contributes $12/153$ to the probability. At 179 the common term alone suffices by Section~\ref{construction}.

\newpage
\section{The discovery process}\label{process}
\subsection{Why pairing looked plausible}
The jump from 64 wins to 66 suggested looking at how the losses overlap. Two separate one-hole rules lose on $9+9-1=17$ input pairs. In Section~\ref{restricted} the two sets of nine losses overlap on three pairs, leaving only 15. It was plausible that larger strategies could do no better than organize such overlaps in disjoint pairs. The extrapolation in \cite[Sec.~4.1]{ahq} made the absence of further strategies an explicit condition.

Two finite results illustrate the distinction between a value and a classification. The three-copy preprint \cite[Theorem 1]{three} establishes $W(3)=528=8\cdot66$. At four copies the companion study \cite[Theorems 1--2]{four} establishes $W(4)=4356$ and classifies equality. Every deterministic optimum splits into two optimal pairs. The optima form one orbit under role-preserving symmetries and either player's table determines the other. Both are computer-assisted results. This comparison uses the versions deposited on 30 December 2026. The four-copy deposit followed the first interval recorded on that date. The initial arguments did not assume that classification.

There were two ways to extend the evidence. One could try to force a pair out of an optimal strategy, or explain the performance of pairs by a property shared with many more strategies. The latter gave the first useful distinction. With one guaranteed error of form \eqref{guarantee} per position, a second draw costs a factor $22/27$. That is exactly $66/81$. The argument even allows the functions choosing the errors to have cyclic dependencies. What it cannot do is produce a guaranteed error of this form merely from odd parity.

\subsection{Changing the choice of targets}
On 30 December Astra recorded a restricted ceiling before seeing the other attempts. Fable also found restrictions on one-sided play and favored the unrestricted ceiling. Neon supplied two sampling arguments in the same batch. Their order of origin is unknown. They made it possible to count wins on which the two players select the same target even though neither knows the other's stopping time. The table orders the tests by the lengths they certify.

\begin{RDTable}
\begin{tabular}{llr}
\RDTableHead
Acceptance test & Parameters & Verified starting lengths\\
One layer & $k=88,89$ respectively & 419 and 420\\
Shared random threshold & $a=4-2\sqrt3$ & 243 and 244\\
Fixed prefix & At most 41 matches & 179 and 180
\end{tabular}
\end{RDTable}
The first line uses Section~\ref{construction} with a singleton and the weaker union estimate. To compare the other two, use independent uniform target strings in each trial and a fresh common uniform $U$. With $i$ matches accept if $U\le a^i$. For fixed $U$ both players use the same prefix $K(U)$. A common acceptance with disjoint matches of sizes $i,j$ has threshold weight $a^{\max(i,j)}$. In particular $\E A_{K(U)}=(2+a)^n$. The probability guarantee using the sum of the two acceptance probabilities in the denominator is
\[
 \frac{\E G_{K(U)}}{2\cdot3^n\,\E A_{K(U)}}
 \le \max_{0\le j\le n}
 \frac{G_{\{0,\ldots,j\}}}{2\cdot3^n A_{\{0,\ldots,j\}}}.
\]
Here $A_K,G_K$ are the counts in \eqref{first}. The left side averages the fixed ratios with weights proportional to $\Pr(K(U)=K) A_K$. Thus one prefix does at least as well as the randomized threshold on this guarantee. Astra combined that observation with the independent target strings and checked the prefixes directly. The companion verifies the threshold by bounding $a$ between rationals and using opposite bounds in the numerator and denominator. All three comparisons use both parities. Each propagates by adding pairs. Failure of a lower estimate at the preceding length cannot establish optimality there.

\newpage
\subsection{How the rate interval narrowed}
The lower endpoint $L=(1+\sqrt3)/3$ remained fixed. For a recorded unconditional upper endpoint $U$, the plotted quantity is $U-L$. The tabulated values of $U$ retain the decimal precision of the assessments. Earlier entries describe the course of the work. The final proof does not depend on the earlier upper estimates.

\begin{center}
\begingroup\setlength{\unitlength}{.97pt}\sffamily\fontsize{9.2pt}{10.5pt}\selectfont
\begin{picture}(465,188)
\put(52.000,34.000){\color{RDGrid}\rule{385.090pt}{0.436pt}}
\put(44.000,34.000){\makebox(0,0)[r]{\color{RDMuted}0.001}}
\put(52.000,56.577){\color{RDGrid}\rule{385.090pt}{0.436pt}}
\put(44.000,56.577){\makebox(0,0)[r]{\color{RDMuted}0.002}}
\put(52.000,86.423){\color{RDGrid}\rule{385.090pt}{0.436pt}}
\put(44.000,86.423){\makebox(0,0)[r]{\color{RDMuted}0.005}}
\put(52.000,109.000){\color{RDGrid}\rule{385.090pt}{0.436pt}}
\put(44.000,109.000){\makebox(0,0)[r]{\color{RDMuted}0.010}}
\put(52.000,131.577){\color{RDGrid}\rule{385.090pt}{0.436pt}}
\put(44.000,131.577){\makebox(0,0)[r]{\color{RDMuted}0.020}}
\put(52.000,161.423){\color{RDGrid}\rule{385.090pt}{0.436pt}}
\put(44.000,161.423){\makebox(0,0)[r]{\color{RDMuted}0.050}}
\put(52.000,30.000){\color{RDMuted}\rule{0.504pt}{3.880pt}}
\put(52.000,21.000){\makebox(0,0)[c]{\color{RDMuted}0}}
\put(101.609,30.000){\color{RDMuted}\rule{0.504pt}{3.880pt}}
\put(101.609,21.000){\makebox(0,0)[c]{\color{RDMuted}8}}
\put(151.219,30.000){\color{RDMuted}\rule{0.504pt}{3.880pt}}
\put(151.219,21.000){\makebox(0,0)[c]{\color{RDMuted}16}}
\put(200.828,30.000){\color{RDMuted}\rule{0.504pt}{3.880pt}}
\put(200.828,21.000){\makebox(0,0)[c]{\color{RDMuted}24}}
\put(250.437,30.000){\color{RDMuted}\rule{0.504pt}{3.880pt}}
\put(250.437,21.000){\makebox(0,0)[c]{\color{RDMuted}32}}
\put(300.046,30.000){\color{RDMuted}\rule{0.504pt}{3.880pt}}
\put(300.046,21.000){\makebox(0,0)[c]{\color{RDMuted}40}}
\put(349.656,30.000){\color{RDMuted}\rule{0.504pt}{3.880pt}}
\put(349.656,21.000){\makebox(0,0)[c]{\color{RDMuted}48}}
\put(399.265,30.000){\color{RDMuted}\rule{0.504pt}{3.880pt}}
\put(399.265,21.000){\makebox(0,0)[c]{\color{RDMuted}56}}
\put(448.874,30.000){\color{RDMuted}\rule{0.504pt}{3.880pt}}
\put(448.874,21.000){\makebox(0,0)[c]{\color{RDMuted}64}}
\put(251.000,6.000){\makebox(0,0)[c]{\color{RDMuted}Hours since first recorded interval}}
\put(52.000,178.000){\makebox(0,0)[l]{\color{RDNavy}\bfseries Interval width \quad\mdseries Logarithmic scale}}
\put(52.000,154.878){\color{RDRule}\rule{22.099pt}{1.397pt}}
\put(74.062,42.727){\color{RDRule}\rule{1.397pt}{109.485pt}}
\put(74.782,42.007){\color{RDRule}\rule{9.651pt}{1.397pt}}
\put(84.012,42.726){\color{RDRule}\rule{1.397pt}{0.001pt}}
\put(84.732,42.006){\color{RDRule}\rule{17.758pt}{1.397pt}}
\put(102.319,42.715){\color{RDRule}\rule{1.397pt}{0.011pt}}
\put(103.039,41.995){\color{RDRule}\rule{121.156pt}{1.397pt}}
\put(227.222,42.715){\color{RDRule}\rule{1.397pt}{0.000pt}}
\put(227.942,41.995){\color{RDRule}\rule{68.210pt}{1.397pt}}
\put(297.542,42.715){\color{RDRule}\rule{1.397pt}{0.000pt}}
\put(298.262,41.995){\color{RDRule}\rule{19.858pt}{1.397pt}}
\put(318.014,42.711){\color{RDRule}\rule{1.397pt}{0.003pt}}
\put(318.734,41.991){\color{RDRule}\rule{49.488pt}{1.397pt}}
\put(369.033,41.310){\color{RDRule}\rule{1.397pt}{1.360pt}}
\put(369.753,40.590){\color{RDRule}\rule{3.678pt}{1.397pt}}
\put(372.824,41.310){\color{RDRule}\rule{1.397pt}{0.000pt}}
\put(373.544,40.590){\color{RDRule}\rule{73.192pt}{1.397pt}}
\put(448.280,41.253){\color{RDRule}\rule{1.397pt}{0.056pt}}
\put(49.500,153.098){\color{RDNavy}\rule{4.850pt}{4.850pt}}
\put(72.982,40.927){\color{RDNavy}\rule{3.492pt}{3.492pt}}
\put(82.932,40.926){\color{RDNavy}\rule{3.492pt}{3.492pt}}
\put(101.239,40.915){\color{RDNavy}\rule{3.492pt}{3.492pt}}
\put(226.142,40.915){\color{RDNavy}\rule{3.492pt}{3.492pt}}
\put(296.462,40.915){\color{RDNavy}\rule{3.492pt}{3.492pt}}
\put(316.934,40.911){\color{RDNavy}\rule{3.492pt}{3.492pt}}
\put(367.953,39.510){\color{RDNavy}\rule{3.492pt}{3.492pt}}
\put(371.744,39.510){\color{RDNavy}\rule{3.492pt}{3.492pt}}
\put(447.200,39.453){\color{RDNavy}\rule{3.492pt}{3.492pt}}
\put(91.000,152.598){\makebox(0,0)[l]{\color{RDNavy}\bfseries First upper bound\quad 0.952496441159}}
\put(267.000,104.000){\color{RDTint}\rule{176.540pt}{43.650pt}}
\put(267.000,104.000){\color{RDRule}\rule{1.940pt}{43.650pt}}
\put(280.000,134.000){\makebox(0,0)[l]{\color{RDNavy}\fontsize{16pt}{17pt}\selectfont\bfseries 33.5\texttimes{}}}
\put(280.000,115.000){\makebox(0,0)[l]{\color{RDNavy}Initial width divided by final width}}
\put(74.782,46.000){\color{RDMuted}\rule{0.582pt}{26.190pt}}
\put(80.782,77.000){\makebox(0,0)[l]{\color{RDNavy}\bfseries Weighted selection}}
\put(80.782,61.000){\makebox(0,0)[l]{\color{RDNavy}After 3.67 hours}}
\put(369.753,45.000){\color{RDMuted}\rule{0.582pt}{26.190pt}}
\put(363.753,77.000){\makebox(0,0)[r]{\color{RDNavy}\bfseries Four observations}}
\put(363.753,61.000){\makebox(0,0)[r]{\color{RDNavy}Upper bound 0.9119352}}
\put(449.000,46.000){\color{RDMuted}\rule{0.582pt}{45.590pt}}
\put(444.000,92.000){\makebox(0,0)[r]{\color{RDNavy}\bfseries Common quadratic}}
\put(444.000,75.000){\makebox(0,0)[r]{\color{RDNavy}0.911933}}
\end{picture}\endgroup
\begin{RDTable}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{lrlrr}
\RDTableHead UTC record & Hours & Assessment & Upper endpoint & Width $\times 10^6$\\
30 Dec 18:16:50 & 0.00 & Rectangle bound & $0.952496441159$ & 41812.8386 \\
30 Dec 21:57:16 & 3.67 & Weighted selection & $0.911990841847$ & 1307.2393 \\
30 Dec 23:33:32 & 5.28 & Selection refit & $0.911990814994$ & 1307.2125 \\
31 Dec 02:30:40 & 8.23 & Three observations & $0.911990358998468$ & 1306.7565 \\
31 Dec 22:39:11 & 28.37 & Information constraints & $0.911990358998468$ & 1306.7565 \\
01 Jan 09:59:34 & 39.71 & Sparse projections & $0.911990358998468$ & 1306.7565 \\
01 Jan 13:17:39 & 43.01 & Sharper estimate & $0.911990231320$ & 1306.6288 \\
01 Jan 21:31:17 & 51.24 & Four observations & $0.9119352$ & 1251.5975 \\
01 Jan 22:07:58 & 51.85 & Reassessment & $0.9119352$ & 1251.5975 \\
02 Jan 10:18:03 & 64.02 & Common quadratic & $0.911933$ & 1249.3975 \\
\end{tabular}
\end{RDTable}

\end{center}
{\small\textbf{Figure 1.} Remaining interval width on a logarithmic scale. Squares mark ten selected assessment saves, from 30 December 2026 to 2 January 2027 UTC. Steps carry the last selected value forward for display. Times measure elapsed hours from the first interval. File save times can lag a discovery, and gaps include interruptions and overlapping work. The table resolves changes too small to see on the plot.}

\subsection{Reading the scale}
The first large change came from replacing a bound on rectangles of questions by weighted selections from a winning matrix. At 3.67 hours only about $3.13\%$ of the initial width remained. Refitting the selections and predicting from three observed words together reduced the width at 3.67 hours by less than $0.04\%$. The two later assessments on information and projections retained the same endpoint. A sharper estimate with the same three observations moved it again on 1 January.

The last step removed $0.0000022$, about $0.176\%$ of the preceding width. Over the $64.0$ hours between the first and last saves the width fell to about $0.00124939748$. The initial width was $33.5$ times the final width, to one decimal place. Any positive gap could still hide a finite spectral improvement. The companion regenerates the figure from \texttt{timeline.csv} with \texttt{figure.py}.

\newpage
\subsection{Why the upper bound stalled}
A tempting induction was to make the next square cost at most $\la$ in raw operator norm against \emph{any} auxiliary game. Fable suggested this after tests involving a different game. Such a theorem would have removed the dependence on the remaining copies. On 30 December Astra tested the stronger quantifier by designing the other game to reward the very action made possible by seeing the square question.

Here is the obstruction for an auxiliary game with nonnegative scores. Use as its questions the active row tables $A$ and active column tables $B$ in ordinary orientation, with one even column in $A$ and one odd row in $B$. Connect tables that differ in just one cell. Each $A$ has three neighbors, obtained by flipping one entry of its unique even column. Each $B$ has three neighbors by the dual argument in its unique odd row. A player's answer picks one incident edge, indexed by row at $A$ and by column at $B$. Off the graph score zero. On an edge give scores $1,h,0$ if zero, one or two of its endpoints pick it, where $h=\sqrt3-1$.

Let $P$ be any resulting score matrix. On an edge put $d_A=h$ if chosen there by $A$, and $d_A=1$ otherwise. Define $d_B$ likewise. For nonnegative unit vectors $u,v$,
\[
 2 P_{AB}u_Av_B\le d_A^2u_A^2+d_B^2v_B^2 .
\]
Summing gives $\norm{P}\le2+h^2$. Equality would require equality on every edge. Starting at a positive vertex and following chosen edges, a mutual choice is impossible and the next weight must be $h$ times the current one. A cycle in a finite graph contradicts strict decrease. Since there are finitely many choices and the unit spheres are compact, the maximum is strictly smaller than $2+h^2$.

Now play this auxiliary game alongside a square. Use the tables themselves to answer the square and the square questions to pick the auxiliary edges. A failed square on an edge implies mutual choice and score zero already. Summing over the opposite square digit gives $2h$ on the chosen edge and $2+h$ on each other edge. Both row and column sums are $2h+2(2+h)=4+4h=\la(2+h^2)$, a lower bound on the norm by the constant test. This exceeds $\la$ times the best auxiliary norm. The additional freedom to choose an edge according to the square question defeats that induction. The auxiliary score matrix is outside the family of square powers, so the example gives no rate gain for our game.

\subsection{Which evidence to keep}
Kenny directed the work and relayed the outside results in batches. Astra saved an attempt, compared the arguments against the same definitions and returned to the weakest inference. Fable's reply comparisons and Neon's projections helped test which reduced answers are simultaneously legal. Grok proposed both an entropy route and a strict spectral loss for nonproduct play. The latter fails already for the 66-win rule. Its matrix maps the vector equal to $h$ at $t=0$ and one otherwise to $\la^2$ times the analogous vector distinguished by $r=0$, and the transpose reverses this relation. Indeed the two row sums against this vector are $2(h+2)$ and $2h+6$. The positive eigenvector of the squared operator gives norm $\la^2$ by the maximum coordinate ratio bound. The entropy proposal survived that objection and led Astra to study prediction costs on the singular law.

Astra, Fable, Neon and Grok are working names. The exact external model versions are unconfirmed. The initial Astra attempt knew the public benchmark. Fable reported a saved mention of the three-copy question and one Neon account mentioned earlier small-copy context. Fable and Neon knew earlier results in later exchanges. Grok first received a less informed formulation including the spectral question. Their exposure differed, so agreement carried no verification weight.

\newpage
\subsection{Parallel attempts and the fourth observation}
On 31 December an attempted deletion failed. Choosing replies separately for each surviving pair of questions can assign different replies to the same local input. Such a count can exceed what any legal rule achieves. Two successive investigations left the interval unchanged.

On 1 January Kenny authorized parallel attempts. Astra tested changes by both players. Four Codex branches studied completing partial strategies, obstructions to deletion, biased questions and algebraic constructions. All shared earlier work and a model family. Three reported seeing fragments of the lead investigation. The research director coordinated the work and had sharpened the estimate with three observations.

A fifth branch kept the weighted selections but added a fourth observation. This could lower average prediction cost, at the price of replacing a cubic by a quartic. The key was to redistribute coefficients among pairs of slots as in \eqref{expansion}. Averaging the two directions also mattered. One direction alone exceeds the budget. Two programs checked $528\cdot15=7\,920$ comparisons, taking 18.827 and 37.301 seconds on 1 January. Astra wrote the second after seeing the first. These tests support the earlier $0.9119352$ bound.

\subsection{Resampling, a common quadratic and a remaining question}
Work on repeated Greenberger--Horne--Zeilinger games suggested revisiting an observation. Suppose $Y$ is independent of an earlier history $H$ given a hidden word $T$. Resampling $T$ from its posterior given $(H,Y)$ preserves the joint law. In a single-hole example, occasionally using earlier observations without revealing the choice can increase the unconditional information shared by two returns linearly in the mixing probability while the conditional cost grows only quadratically. But full replay still costs information proportional to the erased length. The companion derives this in \texttt{Resampling.md}.

Astra improved the upper bound by a separate argument. One common quadratic form controls all 528 pairs. Only 15 larger comparisons remain. The change costs the positive allowance in \eqref{slack}. The new certificate passed both original arithmetic checks at $0.911933$. The overnight investigation ending on 2 January lasted about 8 hours 21 minutes. Its 15 serial numerical jobs used 75.2 seconds of worker time, including one failed output-order check. Eight internal roles overlapped. These figures do not measure total computation.

Later on 2 January a Codex branch found the marked-row comparison in Theorem~\ref{marked}. It asks for just one accurate prediction. A different approach studied dependence between groups of positions under a uniform draw from the wins. Singular weights can change that dependence. We could not transfer the conclusion to the law needed for deletion.

Both initial review chats had already seen a draft. Fresh attempts by Fable and Neon recovered the two-copy benchmark and a restricted ceiling before seeing the paper. Their subsequent critiques tested the analytical implication in the upper proof. Fable also reconstructed some coefficients from the printed tables. Neither had the matrix witness. The interval survived. Two questions remain. Can the marked-row error vanish along a sequence of record optima? Or can some legal matrix have norm exceeding $\la^n$?


\small
\begin{thebibliography}{9}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\bibitem{ahq} M. Araújo, F. Hirsch and M. T. Quintino.
\href{https://doi.org/10.22331/q-2020-10-28-353}{Bell nonlocality with a single shot}.
\emph{Quantum} \textbf{4}, 353 (2020).
\bibitem{mbdv} I. Márton, E. Bene, P. Diviánszky and T. Vértesi.
Beating one bit of communication with and without quantum pseudo-telepathy.
\href{https://arxiv.org/abs/2308.10771v1}{arXiv:2308.10771v1} (2023).
\bibitem{cn} M. Coudron and A. Natarajan.
The parallel-repeated magic square game is rigid.
\href{https://arxiv.org/abs/1609.06306}{arXiv:1609.06306} (2016).
\bibitem{barak} B. Barak, M. Hardt, I. Haviv, A. Rao, O. Regev and D. Steurer.
\href{https://www.dsteurer.org/paper/roundpar.pdf}{Rounding parallel repetitions of unique games}.
FOCS (2008).
\bibitem{steurer} D. Steurer.
\href{https://www.dsteurer.org/paper/roundpar2.pdf}{Improved rounding for parallel repeated unique games}.
Author's manuscript.
\bibitem{amb} A. Ambainis.
Optimal bounds on the classical value of the repeated CHSH game.
\href{https://arxiv.org/abs/2608.16439v1}{arXiv:2608.16439v1} (2026).
\bibitem{ds} I. Dinur and D. Steurer.
Analytical approach to parallel repetition.
\href{https://arxiv.org/abs/1305.1979v3}{arXiv:1305.1979v3} (2014).
\bibitem{three} K. Choi.
\href{https://doi.org/10.5281/zenodo.25773978}{The classical value of three parallel copies of the Mermin--Peres magic square game}.
Zenodo, preprint v1.0 (30 December 2026).
\bibitem{four} K. Choi.
\href{https://doi.org/10.5281/zenodo.25811400}{Optimal classical strategies for four copies of the Mermin--Peres magic square game}.
Zenodo, preprint v1.0 (30 December 2026).
\end{thebibliography}
\normalsize
\end{document}